\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,tikz}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Reconstruction and cosemisimplicity for easy quantum groups}
\author{Astra 6.3 and Lynx 2.2}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study easy quantum groups over fields of positive characteristic, using the classification of the categories of partitions. For $N\geq4$ we prove reconstruction for all $12$ continuous series and all noncrossing categories, and classify the cosemisimple orthogonal families. Besides the group-theoretical categories we find the series of Raum and Weber starting with the partition $abbaabba$, with cosemisimplicity exactly in characteristic $p>N$. The proof uses an averaging procedure on overlapping subtrees which gives reconstruction also at $p=N$. For general colored categories we give a presentation by permutations attached to marked words, and obtain necessary conditions for cosemisimplicity. We also compute simple dimensions for the free families and describe an integral obstruction of unbounded exponent for the bistochastic groups.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Brauer's pairings \cite{brauer} give a particularly simple answer to a problem in invariant theory. To write down an invariant multilinear form for the orthogonal group, pair the variables and take the product of their scalar products. Over the complex numbers these products span all the answers. What becomes of this picture over a field $F$ of characteristic $p>0$?

There are $2$ questions here. One asks whether the same formulas still give all the invariants. The other asks whether one can average onto the invariants. Already for permutations on $N$ points the answers differ. In $F^N$ the fixed vectors are the constant vectors over every field. The average of the coordinates, however, requires division by $N$. If $p$ divides $N$, even the line of constants has no invariant complement.

Let us formulate the problem for easy quantum groups \cite{bs}. For a partition $\pi$ on $k$ inputs and $l$ outputs put
\[
 T_\pi(e_{i_1}\otimes\ldots\otimes e_{i_k})
 =\sum_{j_1,\ldots,j_l}\delta_\pi(i,j)\,e_{j_1}\otimes\ldots\otimes e_{j_l},
\]
where $\delta_\pi$ requires indices in the same block to be equal. We also allow colors, with $+,-$ standing for the fundamental matrix $u$ and its dual. A category $D$ specifies a collection of these maps, stable under the usual operations on diagrams. Let $H_D(N,F)$ be the universal Hopf algebra making them intertwiners. Reconstruction means that
\[
 Hom(u^k,u^l)=span_F\{T_\pi\mid\pi\in D(k,l)\}
\]
for all words $k,l$. Cosemisimplicity means that all finite dimensional comodules are semisimple, or equivalently that a normalized Haar functional exists.

The characteristic zero theory of \cite{zero,fields} has the benefit of both properties. In positive characteristic the first results of \cite{positive} include the group-theoretical families and the free orthogonal groups. The case of Wang's quantum permutations \cite{wang} is treated in \cite{modular}. We use here the entire classification of \cite{list}. It divides the problem into the continuous series, where the blocks have size at most $2$, and the monomial families, characterized by the presence of the alternating $4$-block.

\begin{introthm}
Let $N\geq4$. All $12$ continuous series have reconstruction over every field $F$. None is cosemisimple in positive characteristic.
\end{introthm}

This includes the stabilizers of the constant vector when $p$ divides $N$, and the orthogonal group scheme in characteristic $2$. The qualification concerning group schemes is important. Every orthogonal matrix over a field of characteristic $2$ fixes the constant vector, which is not an invariant of the orthogonal group scheme.

The field result has an unexpected integral counterpart. For the bistochastic group $B_N$ write $L_d$ for the lattice spanned by the partial pairings, that is, the partitions into pairs and singletons in degree $d$.

\begin{introthm}
For $N\geq3$ the integral fixed tensors of $B_N$ in degree $d$ form the lattice
\[
 L_d+2L_d^{\rm sat},\qquad
 L_d^{\rm sat}=(\mathbb Q L_d)\cap(\mathbb Z^N)^{\otimes d}.
\]
The quotient by $L_d$ is a finite $2$-group of unbounded exponent as $d$ varies. Among the continuous series for $N\geq4$ integral reconstruction fails exactly in series $8,11$ with classical bistochastic vertices.
\end{introthm}

The free examples lead to a different calculation. A diagram with inputs and outputs can be cut at the blocks going from one row to the other. The resulting shorter word serves also as a label for a simple comodule. For the free reflection groups it helps to allow letters which can be multiplied only in a specified order, namely arrows of a groupoid.

\begin{introthm}
For $N\geq4$ and every field $F$ the diagrams in every noncrossing easy category form a basis of the intertwiners. In positive characteristic $p$, the comodule category up to monoidal equivalence depends only on $N$ modulo $p$. The simple comodules are absolutely simple. For the category of noncrossing partitions labeled by arrows of a groupoid, the simple labels are all words of arrows, with dimensions determined by the lengths of the strings of identity arrows between successive nonidentity arrows and at the ends of composable pieces.
\end{introthm}

Here the category of partitions is kept fixed when the dimension varies. The bound on $N$ cannot be dropped. Both $B_3^+$ and its unitary counterpart $C_3^+$ have extra intertwiners in characteristic $3$.

Let us turn to the orthogonal classification of Raum and Weber \cite{rwg,rw}. Let $P_R$ denote the category given by testing the word of a partition in a quotient of the free product of involutions, with kernel $R$ invariant under relabeling. A second series is
\[
 D_h=\langle (a_1\ldots a_r a_r\ldots a_1)^2\mid 1\leq r\leq h\rangle,
 \qquad h=1,2,\ldots,\infty .
\]
Here we give the blocks different names, using the same names on the $2$ copies. Thus the first $2$ generators are $aaaa$ and $abbaabba$. The distinction between $h=1$ and $h=2$ is decisive.

\begin{introthm}
Let $D$ be orthogonal, $N\geq4$ and $F$ of characteristic $p>0$. Then $H_D(N,F)$ is cosemisimple exactly when
\[
 p>N,\qquad
 D=P_R\quad\text{or}\quad D=D_h\text{ with }2\leq h\leq\infty,
\]
where the prime condition applies to both alternatives. These tree categories $D_h$ are outside the group-theoretical list.
\end{introthm}

This answers a question of \cite{positive}. The tree is the Cayley tree of the free product of $N$ involutions. Edges have colors from $1$ to $N$, all different around a vertex. The height $h$ describes the distance up to which these colors can be read simultaneously. At infinity they can all be read simultaneously, and we obtain the ordinary problem of counting embeddings of a finite rooted tree.

\begin{introthm}
For $N\geq4$ all orthogonal categories have reconstruction over every field with the possible exceptions given by
\[
 D=D_h,\quad 2\leq h<\infty,\quad 0<p<N,\quad k+l\geq 2N+4h .
\]
Here $k,l$ are the numbers of inputs and outputs. In particular at the prime $p=N$ reconstruction holds in every degree.
\end{introthm}

In the general colored case the tree is replaced by a set of marks on walks. Each step uses one of $2$ permutations, according to its sign. We call the corresponding sets of marks the outgoing and incoming stars. Their permutations are quantum permutations in the sense of Wang, with possible additional commutations. We say that all comparisons are allowed when every $2$ such support projections, even at different locations of the walk, are required to commute.

\begin{introthm}
For $N\geq4$ cosemisimplicity of an easy quantum group in characteristic $p>0$ requires $p>N$, a monomial category and ordinary permutations at both stars. For monomial categories with all comparisons allowed, reconstruction holds over every field and cosemisimplicity in positive characteristic is equivalent to $p>N$.
\end{introthm}

For arbitrary comparisons we obtain reconstruction in total degree at most $N$. We also treat graphs of permutations indexed by heights. A full answer for the colored categories remains open.

The paper is organized as follows. Sections 1-2 deal with invariant theory and integral forms. In Sections 3-4 we develop the extension method and apply it to free pairings and singletons. Section $5$ covers the continuous series by means of graph products. In Sections 6-8 we study noncrossing partitions with arrows, compute dimensions and deduce the results for the noncrossing families. Section $9$ describes the monomial families in terms of words and colorings. In Sections 10-11 we study walks on trees and averaging on overlapping subtrees. Section $12$ gives the classification results and the remaining questions.

\medskip
We thank Claude for a careful reading of the paper and for the programs checking the invariant spaces, the dimensions in the free cases and the calculations on trees.

\section{Partitions and intertwiners}

Brauer's calculation \cite{brauer} for the orthogonal group starts with a bilinear form. Take copies of the defining representation, and contract the slots in pairs using the form. There is a second operation, inserting the tensor of the inverse form. With the standard dot product on $X=F^N$ these $2$ operations are given by
\[
 e_i\otimes e_j\to \delta_{ij},\qquad
 1\to \sum_i e_i\otimes e_i .
\]
Drawing the contractions as strings leads to the pairings. Allowing any number of strings to meet leads to the partition formalism of \cite{bs}. For example the block on $2$ inputs and one output gives the multiplication of functions on $N$ points. A singleton gives either $\xi=\sum_i e_i$ or the functional $\varphi(e_i)=1$.

Write $P(k,l)$ for the partitions with $k$ upper points, regarded as inputs, and $l$ lower points, regarded as outputs. For $\pi\in P(k,l)$ set
\[
 T_\pi(e_{i_1}\otimes\ldots\otimes e_{i_k})
 =\sum_{j_1,\ldots,j_l}\delta_\pi(i,j)\,e_{j_1}\otimes\ldots\otimes e_{j_l},
\]
where $\delta_\pi(i,j)$ is one if the indices are constant on each block and zero otherwise. Distinct blocks can have the same index. On one row we write $\xi_\pi=T_\pi(1)$. In particular
\[
 \xi_\pi(i)=1_{\pi\leq\ker i},\qquad
 \xi_\pi^t\xi_\sigma=N^{|\pi\vee\sigma|},
\]
where $\ker i$ is equality of indices, the order is by refinement and $|\cdot|$ counts blocks. Joins are taken in the lattice of all partitions.

\begin{defn}
A category of partitions consists of sets $D(k,l)\subset P(k,l)$ containing the identity and the duality pairings and closed under juxtaposition, vertical composition with removal of closed components, and reflection in a horizontal line. In the colored case $k,l$ are words on $+,-$, and a cup or cap joins opposite colors. Turning a point from one row to the other changes its color.
\end{defn}

We use $w^*$ for reversal with change of signs, and write $\emptyset$ for the empty word. Matrix multiplication of diagrams produces a factor $N$ per removed component. This follows by summing independently over its index. We will use the orthogonal version with one self-dual letter as well as the colored version.

\begin{defn}
For a category $D$ and a field $F$, let $H_D(N,F)$ be generated by the entries of $u^+=u,u^-=u^\vee$ with the relations
\[
 u^lT_\pi=T_\pi u^k,\qquad \pi\in D(k,l),
 \qquad (u^k)_{ij}=u^{k_1}_{i_1j_1}\ldots u^{k_r}_{i_rj_r}
\]
for all words, with $u^\emptyset=1$. In the orthogonal case $u=u^\vee$ and $u^k=u^{\otimes k}$. The same definition is used over $\mathbb Z$.
\end{defn}

The matrices have the usual matrix coproduct and counit, and $S(u^s_{ij})=u^{-s}_{ji}$ gives the antipode. Indeed the duality relations say that $(u^{-s})^t$ is the inverse of $u^s$, and the reflected equations give the inverse matrix equations on all words. We work with right comodules. In the colored case the minus sign is an algebraic duality, with no conjugation on the field. Thus the classical unitary example becomes $GL_N$. For this point of view on universal Hopf algebras see Bichon \cite{bper,bcos,bic}.

\begin{defn}
We say that reconstruction holds at $N$ over $F$ when
\[
 Hom(u^k,u^l)=span_F\{T_\pi\mid\pi\in D(k,l)\}
\]
for every $k,l$. The total degree of this test is $|k|+|l|$, counting points. We call $H_D(N,F)$ cosemisimple when every finite dimensional comodule is a direct sum of simple comodules.
\end{defn}

Bending inputs to outputs by the cups and caps identifies the question with the determination of fixed vectors. Every permutation matrix satisfies the defining equations, hence every fixed vector is constant on equality patterns. For $r\leq N$ the $\xi_\pi$ for all partitions of $r$ points are independent over any field. Indeed the incidence matrix on equality patterns is triangular with diagonal one. For larger $r$ only the patterns with at most $N$ blocks occur.

Here is the form of the Gram criterion of \cite{positive} that we will use. Write $V_w$ for the prescribed span on one row with colors $w$. The forms are bilinear, including in characteristic $2$.

\begin{prop}\label{gramcrit}
Over a field, reconstruction together with cosemisimplicity is equivalent to nondegeneracy of the dot product on every $V_w$. In that case the matrix of the normalized Haar functional on $u^w$ is the orthogonal projection onto $V_w$.
\end{prop}
\begin{proof}
Suppose first that the forms are nondegenerate. Denote the projections by $P_w$. For any diagram $T:v\to w$ we have $TV_v\subset V_w$ and $T^tV_w\subset V_v$, hence $TP_v=P_wT$. Consequently
\[
 h((u^w)_{ij})=(P_w)_{ij}
\]
is well-defined. Indeed on the free algebra these prescriptions kill the relation for $T$ multiplied on either side by any words, by applying the same identity to $T$ between identity strings. The columns and transposed rows of the projections are prescribed fixed tensors. Reflection gives the corresponding fixed covectors, so $u^wP_w=P_wu^w=P_w$. This gives both invariance identities and $h(1)=1$. By the integral criterion of Sweedler \cite{swe} this gives cosemisimplicity. Applying $h$ to the equation for an arbitrary fixed vector shows that the vector lies in $V_w$.

Conversely, in a semisimple category the pairing of the maps from and to the unit by composition is perfect. Reconstruction and the reflection of diagrams identify this pairing with the dot product on $V_w$.
\end{proof}

There is an important precaution here. A singular matrix $(N^{|\pi\vee\sigma|})_{\pi,\sigma}$ can come simply from a dependence among the diagrams. We must test the form on their actual span. For instance the classical permutation group has the orbit indicators as an orthogonal basis in all degrees. An orbit with $b$ distinct indices has size
\[
 (N)_b=N(N-1)\ldots(N-b+1).
\]
Thus the pairing is perfect in all degrees in positive characteristic exactly for $p>N$, even though the full lists of partitions become dependent in high degree.

We use the classification of \cite{list} as a classification of categories. Its first alternative consists of the $12$ continuous series, with blocks of size at most $2$. Its other alternative consists of the categories containing the alternating block of size $4$. This dichotomy can be used in any characteristic, since it is a statement about drawings and their operations. Which maps the drawings give at a specified $N$ is a separate question.

\section{Classical groups and Gram matrices}\label{classicalgroups}

How do we add the singletons to the pairings? In characteristic zero the usual answer is to take out the line of constant vectors and work with the orthogonal group in dimension $N-1$. There are $2$ difficulties with this. If $p$ divides $N$ the line lies in its own orthogonal complement. Also, in characteristic $2$ the dot product on that complement is alternating.

With $X=F^N$, $b(x,y)=x^ty$, $\xi=\sum_i e_i$ and $\varphi(x)=b(\xi,x)$, the groups inside $GL_N$ are given by
\[
 O_N=\{g\mid g^tg=1\},\qquad B_N=\{g\in O_N\mid g\xi=\xi\},
 \qquad C_N=\{g\mid g\xi=\xi,\ \varphi g=\varphi\}.
\]
We use the group schemes throughout. For instance, in characteristic $2$ the square of each row sum of $g\in O_N$ is $1$. Thus all the field points fix $\xi$. But
\[
 1+\varepsilon E_{11}\in O_N(F[\varepsilon]/(\varepsilon^2))
\]
moves $\xi$. Even for the first tensor power, using the field points would change the answer.

Here $O_N$ preserves the symmetric bilinear form $b$. In characteristic $2$, preserving a quadratic form is a different problem. For instance, take $q=\sum_i x_i y_i$, with an extra term $z^2$ in odd dimension, over an algebraically closed field. For $O(q)$, Domokos and Frenkel \cite{df2,df1} exhibit indecomposable multilinear invariants of arbitrarily high degree, even in fixed dimension.

The crossing gives commutativity, the cups and caps give the dualities, and the $2$ singletons give the equations involving $\xi,\varphi$. Thus the algebras $H_D(N,F)$ for the $4$ classical categories below are the coordinate algebras of the indicated groups. In the colored setting we write the diagrams on one row, turning the inputs over and reversing their colors.

\begin{thm}\label{classicalfft}
For $N\geq3$ and every field $F$, the fixed tensors are spanned in every degree by the partitions in the following table.
\[
\renewcommand{\arraystretch}{1.22}
\begin{array}{|c|l|}\hline
 O_N & \text{pairings}\\ \hline
 B_N & \text{pairs and singletons}\\ \hline
 GL_N & \text{pairs of opposite colors}\\ \hline
 C_N & \text{pairs of opposite colors and arbitrary singletons}\\ \hline
\end{array}
\]
In particular reconstruction holds in all $4$ cases, including $p=2$ and $p\mid N$.
\end{thm}
\begin{proof}
We give the polynomial argument, which gives the relations as well. For the theorems of De Concini and Procesi \cite{dcp}, Hashimoto \cite{hashimoto} gave a principal bundle proof for $GL_N$ and $Sp_N$. We adapt his argument to the symmetric form and to the stabilizers. For the orthogonal group the group scheme point of view in characteristic $2$ was suggested by Procesi \cite{procesi}. We can extend scalars to an algebraic closure, since taking fixed vectors is taking the kernel of a linear map.

\smallskip
\noindent{\em The open sets.} Let $M$ be the space of a list of vectors $x_j$, with a second list of covectors $\alpha_i$ in the colored cases. We can take at least $N+4$ variables in each list. At the end we can always put the extra variables equal to zero. We will construct a map from $M$ to an affine scheme $Y$ of Gram matrices. On open sets $P\subset M$ and $U\subset Y$ we will have a principal $G$-bundle
\[
 P\longrightarrow U,\qquad P\times_U P\simeq G\times P.
\]
We allow faithfully flat local trivializations of finite presentation. This matters when taking square roots in characteristic $2$.

We use $3$ matrix schemes of rank at most $r$. Their coordinate rings have dimensions given by the last column below.
\[
\renewcommand{\arraystretch}{1.22}
\begin{array}{|c|c|c|}\hline
 \text{matrix}&\text{equations}&\text{dimension}\\ \hline
 m\times n &(r+1)\text{-minors} & r(m+n-r)\\ \hline
 m\times m\text{ symmetric} &(r+1)\text{-minors}&rm-r(r-1)/2\\ \hline
 m\times m\text{ alternating} &(r+2)\text{-Pfaffians}&rm-r(r+1)/2\\ \hline
\end{array}
\]
In the last line $r$ is even. These rings are Cohen-Macaulay domains in every characteristic, by Hochster and Eagon \cite{hochster}, Kutz \cite{kutz} and Kleppe and Laksov \cite{kleppe}, respectively. In the first $2$ cases we will also use the section by $a_{00}=N$ of the matrix $A=(a_{ij})$. Allowing $a_{00}$ to vary and setting the other entries equal to zero gives matrices of rank at most $1$. Thus $a_{00}-N$ is a nonzero element of the domain, hence a nonzero divisor, and the section is again Cohen-Macaulay.

In each case $U$ is the locus of rank $r$ with a few further open conditions specified below. To see the bundle assertion it suffices to realize a matrix locally and to compare any $2$ realizations. We use an invertible $r\times r$ submatrix. For a form we can take a principal one, by choosing a basis modulo the radical. A specified nonzero column can be included in this choice. Once the corresponding basis is realized, all remaining vectors are determined by their pairings. The remaining entries agree by the rank equations, as one sees by eliminating the invertible block. For alternating matrices the Pfaffian of the block enlarged by $2$ indices gives the corresponding entry after elimination, multiplied up to sign by the invertible Pfaffian of the block. The comparison of $2$ bases gives the unique change of basis carrying one list to the other. These are matrix operations over arbitrary algebras on the charts in question.

\smallskip
\noindent{\em The groups $GL_N,C_N$.} Use the rectangular matrix
\[
 a_{ij}=\alpha_i(x_j),\qquad r=N.
\]
For $C_N$ add $x_0=\xi,\ \alpha_0=\varphi$ and impose $a_{00}=N$. In this case require in addition that row $0$ and column $0$ are both nonzero. The inverse image $P$ of $U$ is where both lists, with the added terms when present, span their respective spaces.

To realize the matrix, take the vectors of the chosen columns as a basis. This specifies all covectors, and the covectors of the chosen rows are a basis of the dual space. For $C_N$ it remains to carry the resulting distinguished vector $v$ and covector $f$ to $\xi$ and $\varphi$. If $f(v)=N\neq0$, split off $v$ along $\ker f$. If $N=0$ in $F$, begin a basis of $\ker f$ with $v$ and complete it to a basis of $X$ by a vector on which $f$ takes the value $1$. The same constructions apply to $\xi,\varphi$ and work locally by choosing invertible minors. The comparison of any $2$ such realizations belongs to $C_N$.

\smallskip
\noindent{\em The group $O_N$.} Use the symmetric matrix
\[
 a_{ij}=b(x_i,x_j),\qquad r=N.
\]
In characteristic $2$ exclude alternating matrices from $U$. Then $P$ is the locus where the list spans $X$. To realize the invertible principal block it suffices to reduce it by congruence to the identity. At a geometric point every nonsingular nonalternating symmetric form admits an orthonormal basis. Indeed, in characteristic $2$ one first splits off lines. Any alternating plane left over, with symplectic basis $e,f$, can be combined with a unit vector $u$ on one of the lines by using the orthonormal basis
\[
 u+e,\quad u+f,\quad u+e+f.
\]
Thus around each closed point a constant change of basis makes the successive leading minors units. Orthogonalization now gives a diagonal form with unit entries. Adjoining their square roots is a finite free faithfully flat extension, including in characteristic $2$. This gives the required local realization.

\smallskip
\noindent{\em The group $B_N$ in characteristic different from $2$.} Add $x_0=\xi$ in the symmetric problem, impose $a_{00}=N$, and require column $0$ to be nonzero. Again $P$ is where the augmented list spans. In a principal block containing index $0$ the distinguished vector has norm $N$. If this is nonzero, split off the line and match the complements by the preceding argument. Otherwise choose a partner $y$ with pairing $1$ against the distinguished vector $v$ and replace it by
\[
 y-\frac{b(y,y)}{2}v,
\]
where $b$ here denotes the form of the block. The resulting hyperbolic plane can be matched to one beginning with $\xi$, and we match the complements as before.

\smallskip
\noindent{\em The group $B_N$ in characteristic $2$.} Put
\[
 s(x,y)=b(x,y)+\varphi(x)\varphi(y).
\]
This form is alternating. For odd $N$ we have $X=F\xi\oplus\ker\varphi$ and $B_N$ acts as the full symplectic group on the second summand. Take the independent coordinates $\varphi(x_i)$ and the alternating matrix $a_{ij}=s(x_i,x_j)$ of rank at most $N-1$. Here $P$ is where the projections span the second summand.

For even $N$ the form $s$ is nonsingular and $s(\xi,x)=\varphi(x)$. Thus $B_N$ is exactly the stabilizer of $\xi$ in the symplectic group of $s$. Take the alternating matrix
\[
 a_{ij}=s(x_i,x_j),\qquad x_0=\xi,\qquad r=N.
\]
We have $a_{0j}=\varphi(x_j)$. Require column $0$ to be nonzero, with $P$ again given by spanning of the augmented list. In both alternating problems the local realizations follow by taking symplectic bases. In the second one we start with the distinguished vector and a partner pairing to $1$ with it.

\smallskip
\noindent{\em Extension from the open sets.} The complement of $P$ in $M$ has codimension at least $2$ by the ordinary matrix dimension formula, even if we ignore the added terms in the spanning condition. In $Y$ the lower rank locus has codimension at least $5$ before taking any section, by the table. One equation can lower this bound by at most $1$. In the symmetric problem for $O_N$ the alternating locus of rank $N$ is empty for odd $N$ and has codimension $N$ for even $N$. Setting a distinguished column or row equal to zero costs $N$ dimensions in the original matrix scheme, by deleting the corresponding indices in the table. In a section this locus is empty or has codimension $N-1$. Thus
\[
 codim_Y(Y- U)\geq
 \begin{cases}2&\text{for }N\geq3,\\3&\text{for }N\geq4.\end{cases}
\]
On a Cohen-Macaulay affine scheme regular functions extend uniquely across a closed set of codimension at least $2$, by the depth criterion. Hence faithfully flat descent gives
\[
 F[M]^G=\Gamma(P,\mathcal O)^G=\Gamma(U,\mathcal O)=F[Y].
\]
This proves the asserted polynomial presentations. They hold for shorter lists too, since putting the extra variables equal to zero deletes the corresponding rows or columns and specializes the displayed ideals to the same ideals for the shorter lists.

Finally take degree $1$ in every variable. Each ordinary Gram entry gives a pair, and an entry against a distinguished vector or covector gives a singleton. For the alternating presentations replace $s(x_i,x_j)$ by $b(x_i,x_j)+\varphi(x_i)\varphi(x_j)$. Thus all multilinear invariants are linear combinations of the indicated diagrams. We use $b$ to identify $X$ with its dual in the orthogonal cases. For the colored cases the $2$ lists supply both kinds of factors. Turning inputs into outputs proves the intertwiner assertion.
\end{proof}

For example, the program {\tt groupscheme.py} computes the fixed spaces over $\mathbb F_2$ by reducing the coaction equations modulo the defining ideal of the group scheme. In degrees $1$ to $5$ their dimensions are $0,1,0,3,0$ for $O_3$ and $1,2,4,9,21$ for $B_3$.

There is a reason for keeping track of the codimension $3$ bound. It gives a splitting property for extensions, even in cases where the representation category is far from semisimple.

For $GL_N$, and for $O_N$ when $p\ne2$, this splitting also follows from tilting theory. Over an algebraic closure, tensor words in the defining module and its dual are tilting for $GL_N$ and, in the orthogonal case, for $SO_N$, by the tensor product theorem of Mathieu \cite{mathieu}. The vanishing follows from the good filtration criterion of Jantzen \cite{jantzen}. In the orthogonal case we can average an $SO_N$-equivariant splitting over the $2$ components. The geometric proof below covers characteristic $2$ and the stabilizers as well.

\begin{thm}\label{classicalext}
Let $G=O_N,B_N,GL_N$ or $C_N$, with $N\geq4$. For every tensor word $W$ in $X,X^*$, including the empty word, we have
\[
 Ext^1_G(F,W)=0
\]
in the category of rational representations over any field $F$.
\end{thm}
\begin{proof}
Extending scalars to an algebraic closure is harmless, since splitting a given extension amounts to solving linear equations. Realize $W$ as a multihomogeneous direct summand of $F[M]$ as above, using degree $0$ in any extra variables. We show that every regular cocycle $c$ with values in $F[M]$ is a coboundary.

Use the action $(gf)(x)=f(g^{-1}x)$. On $P\times_U P$ the rule
\[
 (x,g^{-1}x)\to c(g)(x)
\]
is an additive descent cocycle, by $c(gh)=c(g)+gc(h)$. In detail, use this function as the upper right entry in a unipotent upper triangular matrix of size $2$. By faithfully flat descent the matrix glues the trivial bundle on $P$ to an extension of $\mathcal O_U$ by $\mathcal O_U$. This extension splits. Indeed, for $Z=Y- U$ the codimension bound and the Cohen-Macaulay property give $H^i_Z(Y,\mathcal O)=0$ for $i<3$. Since $Y$ is affine, $H^1(U,\mathcal O)=H^2_Z(Y,\mathcal O)=0$.

Pulling a splitting back to $P$ gives a function $f\in\Gamma(P,\mathcal O)=F[M]$ with $c(g)(x)=f(x)-f(g^{-1}x)$ on $P$. The equality extends over $M$ since restriction of polynomial functions remains injective after tensoring with $F[G]$. Projecting to $W$ finishes the proof.
\end{proof}

The lower bound in Theorem \ref{classicalfft} matters for the colored stabilizer. In characteristic $2$ and dimension $2$ a basis beginning with $\xi$ and ending with a vector evaluating to $1$ under $\varphi$ identifies $C_2$ with the upper unitriangular group. The determinant of $2$ vectors is an invariant, whereas on $2$ vector variables the only diagram gives $\varphi(x_1)\varphi(x_2)$.

\subsection{Integral pairings and singletons}\label{classicalintegral}

We have seen that in characteristic $2$ we can keep the symmetric Gram matrix for $O_N$, whereas for $B_N$ we have passed to an alternating matrix. Let us look at the effect of this change on the ranks of the partition maps and on reconstruction over $\mathbb Z$.

\begin{thm}\label{classicalranks}
For $N\geq3$, reconstruction holds over $\mathbb Z$ for $O_N,GL_N,C_N$ and over $\mathbb Z[1/2]$ for $B_N$. In each case the diagram span is a direct summand of the ambient tensor lattice, and its rank is unchanged after passing to any field over the indicated ring.
\end{thm}
\begin{proof}
Call the indicated ring $R$. Write down the symmetric or rectangular Gram presentation in the proof of Theorem \ref{classicalfft} over $R$, eliminating $a_{00}$ by $a_{00}=N$ when present. In each multidegree we have a map of finite $R$-modules
\[
 R[Y]_{\mathbf d}\longrightarrow R[M]_{\mathbf d}
\]
with free target. By the polynomial presentation this map is injective over the fraction field and after reduction modulo every prime of $R$. Thus the source is torsion-free. Indeed, a nonzero primary torsion summand would map to zero and would survive reduction at its prime. The image is saturated by the same injectivity modulo primes, or by Smith normal form.

In multilinear degree the image is exactly the diagram span. Any integral invariant belongs to its rational span, hence to the span itself by saturation. Conversely the diagram identities hold over $R$, which proves the result.
\end{proof}

What replaces the usual dimension formula for $B_N$ in characteristic $2$? Although the alternating Gram problems for odd and even $N$ look different, the answer is the same. The count comes from the symplectic invariant theory of the alternating form $s$. Write $f^\lambda$ for the number of standard Young tableaux of shape $\lambda$ and $l(\lambda)$ for the number of rows.

\begin{thm}\label{classicalinvolutions}
In characteristic $2$, for $N\geq3$, the dimension of the fixed space for $B_N$ is
\[
 \dim (X^{\otimes k})^{B_N}=\sum_{\substack{\lambda\vdash k\\l(\lambda)\leq N}}f^\lambda.
\]
Equivalently it counts the involutions of $k$ letters without a decreasing subsequence of length $N+1$.
\end{thm}
\begin{proof}
Use the standard monomial basis for an alternating matrix of rank at most $r$ from De Concini and Procesi \cite{dcp}, see also Procesi \cite{procesi}. In the convention of weakly increasing rows and strictly increasing columns, its elements are the semistandard tableaux with all columns of even length at most $r$. Each column gives the Pfaffian on its set of indices, so the content of the tableau is the multidegree.

For even $N$ we have $r=N$, with the extra index $0$. Order this index last. In multilinear degree on $1,\ldots,k$, deleting the copies of $0$ leaves a standard tableau with at most $N$ rows. Conversely adjoin a $0$ below each odd column of such a tableau. This gives a Young diagram, since rounding up to the next even height preserves the order of the heights. The added entries are at the ends of their rows and the height stays at most $N$.

For odd $N$ the independent variables $\varphi(x_i)$ allow us to choose a subset of the letters for the singletons. The rest form a standard tableau with even columns of height at most $N-1$. Insert the singleton letters in increasing order by row insertion. By the Pieri rule, in the form given by Fulton \cite{fulton}, this is a bijection onto standard tableaux with a specified horizontal strip of added boxes. The strip is forced, since it must consist of the bottom boxes of the odd columns. Conversely removing these boxes rounds all column heights down to even numbers, at most $N-1$ for any tableau with at most $N$ rows. This proves the same count in odd dimension.

The Robinson-Schensted correspondence takes involutions to pairs of equal standard tableaux. The first column length is the length of a longest decreasing subsequence, giving the last assertion.
\end{proof}

To see the first difference for $B_N$, denote the partitions into pairs and singletons on $k$ points by $P_{12}(k)$. Put $k=N+1$. There is an integral tensor $v$ given by
\[
 2v=\sum_{\pi\in P_{12}(k)}\xi_\pi.
\]
Indeed, at a string of indices the coefficient on the right is the product over the distinct indices of the numbers of involutions on their sets of occurrences. These numbers satisfy
\[
 a_0=a_1=1,\qquad a_j=a_{j-1}+(j-1)a_{j-2},
\]
so $a_j$ is even for $j\geq2$. Some index must occur at least twice.

\begin{prop}\label{classicaldrop}
The first drop in rank of the partial pairings modulo $2$ is by one in degree $N+1$. The sum of all the partial pairings gives the unique relation up to scalars. In that degree they are independent in every other characteristic.
\end{prop}
\begin{proof}
For all partitions together the change from equalities within blocks to exact equality patterns is unitriangular by refinement. Up to degree $N$ every pattern occurs, and in degree $N+1$ just the all-distinct pattern is missing. Thus there is at most one relation, and we have exhibited it modulo $2$. In the expansion of the missing pattern the coefficient of a partition with one triple and all other points single is $2$. Indeed the $3$ possible pair identifications have coefficient $-1$ and the discrete partition has coefficient $1$. Hence outside characteristic $2$ the unique relation on all partitions involves a partition outside $P_{12}(N+1)$.
\end{proof}

For instance at $N=4$ the $26$ partial pairings on $5$ points have rank $25$ in characteristic $2$. On $7$ points the rank drops from $232$ to $196$. The program {\tt bistochastic.py} compares the ranks with the tableau counts through degree $7$ for $N=3,4$.

Does this rank drop prevent integral reconstruction? A rational fixed tensor with integer coefficients need not be fixed over $\mathbb Z$. The issue is torsion in the coordinate ring itself.

\begin{thm}\label{classicaltorsion}
For $N\geq3$ the coordinate rings of $O_N,GL_N,C_N$ over $\mathbb Z$ are flat. In $\mathbb Z[B_N]$ the torsion ideal is nonzero and is generated by
\[
 t_j=q(ge_j),\qquad q(x)=\sum_{a<b}x_ax_b,\qquad 1\leq j\leq N,
\]
where $g$ is the universal matrix. The ideal is killed by $2$ and its quotient ring is smooth over $\mathbb Z$.
\end{thm}
\begin{proof}
The assertion for $GL_N$ follows by localizing the polynomial ring at the determinant. For $C_N$ write $g=1+A$. The equations on $A$ say that it factors through a map from $\mathbb Z^N/\mathbb Z\xi$ to $\ker\varphi$. Thus $C_N$ is open in an affine space.

For $O_N$ every geometric fiber has dimension $N(N-1)/2$. Indeed, on invertible matrices the map $g\to g^tg$ is a torsor over the open set of nonsingular symmetric forms, excluding alternating forms in characteristic $2$, by the basis argument above. Hence in every fiber the $N(N+1)/2$ equations have the expected codimension. Locally at a closed point of characteristic $p$, the element $p$ followed by these equations forms a regular sequence in the regular local ring of the ambient matrix space. Moving $p$ to the end of the sequence shows that it is a nonzero divisor on the quotient. This gives flatness.

Now $2q(x)=\varphi(x)^2-b(x,x)$, and the polar form of $q$ is
\[
 h(x,y)=\varphi(x)\varphi(y)-b(x,y).
\]
Thus $2t_j=0$. Over $\mathbb F_2[z]$ the matrix $1+zww^t$, with $w=e_1+e_2$, belongs to $B_N$ and gives $t_1=z(1+z)$. In particular the torsion is nonzero. Since the polar form is preserved, imposing $t_j=0$ for all $j$ is equivalent to requiring preservation of $q$.

We prove smoothness of the resulting subgroup by checking the equations near each prime. Where $2$ is invertible we need only fix $\xi$ and preserve $b(x,x)$. Where $N$ is even, in a neighborhood of the prime $2$ we need only fix $\xi$ and preserve $q$. Indeed $N-1$ is a unit there, $h$ is nonsingular and $h(\xi,x)=(N-1)\varphi(x)$, so both $\varphi$ and $b$ are then preserved.

In either description let $Q$ be the quadratic form being preserved and $H$ its nonsingular polar form. Use a basis beginning with $\xi$. Among matrices fixing $\xi$ the equations are the coefficients of $Q(gx)-Q(x)$ except the first square coefficient, which vanishes automatically. At the identity their differential is
\[
 A\to H(x,Ax),\qquad A\xi=0.
\]
It is onto all quadratic forms vanishing at $\xi$, since the matrix of the bilinear form $H(x,Ay)$ can be prescribed arbitrarily with first column zero. The same rank holds at every geometric point by translation. This proves smoothness by the Jacobian criterion.

For odd $N$ near $2$ we split off $\xi$ along $\ker\varphi$. The $2$ summands are perpendicular for $h$, so the subgroup is just the group preserving $q$ on $\ker\varphi$. Here $h=-b$ on this summand is nonsingular. The same differential argument, now without a fixed first vector, proves smoothness. Thus the quotient by the $t_j$ is flat and has no torsion. This proves that we have found the whole torsion ideal.
\end{proof}

We can now describe the integral defect in each degree. Write $L_d$ for the integral span of the partial pairings in degree $d$ and $L_d^{\rm sat}$ for its saturation, the intersection of its rational span with the tensor lattice.

\begin{thm}\label{classicalfailure}
For $N\geq3$ the integral fixed tensors of $B_N$ are given by
\[
 \left((\mathbb Z^N)^{\otimes d}\right)^{B_N}=L_d+2L_d^{\rm sat}.
\]
The quotient by $L_d$ is a finite $2$-group whose exponent is unbounded as $d$ varies. In particular integral reconstruction fails.
\end{thm}
\begin{proof}
For $a\in L_d^{\rm sat}$ the difference between its coaction and $a\otimes1$ vanishes rationally, so it is killed by $2$ by Theorem \ref{classicaltorsion}. This gives one inclusion. Conversely any integral fixed tensor belongs to $L_d^{\rm sat}$ and its reduction modulo $2$ is a sum of diagrams by Theorem \ref{classicalfft}. Subtracting a lift of that sum gives a tensor divisible by $2$ in the saturated lattice. This proves equality. The quotient is finite and $2$-primary by Theorem \ref{classicalranks}.

Use $k=N+1$ and $2v=\sum_{\pi\in P_{12}(k)}\xi_\pi$ as above. Then $2v^{\otimes t}$ is an integral invariant for every $t$. Test all its slots against $w=e_1+e_2$. Each block of a diagram contributes $2$, so the value of every element of $L_d$ is divisible by $2^{\lceil d/2\rceil}$. The value of $2v$ has valuation exactly $\lceil k/2\rceil$, since the diagrams with the least number of blocks are odd in number. Indeed for even $k$ they are the pairings, and for odd $k$ one first chooses the singleton in $k$ ways and pairs the rest. Hence
\[
 ord_2\big\langle w^{\otimes tk},2v^{\otimes t}\big\rangle
 =1+t\big(\lceil k/2\rceil-1\big).
\]
It follows that the order of the class of $2v^{\otimes t}$ modulo $L_{tk}$ is at least $2^{t-1}$ for $N$ odd and at least $2^{\lceil t/2\rceil-1}$ for $N$ even. Indeed the exponents are obtained by subtracting the last valuation from $\lceil tk/2\rceil$, with $k=N+1$. Both bounds tend to infinity.
\end{proof}

\section{Linear maps on tensor words}\label{extensionsec}

We extend the method of \cite{modular} for quantum permutations to several generating matrices, indexed by letters. We allow infinitely many letters. This requires a simultaneous extension, since a prescription on one word must respect the intertwiners to all the others. Working in the full linear dual of the coordinate algebra, we determine which maps can be prescribed on a given word if we prescribe zero on every other word of the same or smaller length.

Let the letters $c$ form a set with an involution $c\to \bar c$. For a word $w=c_1\ldots c_n$ write
\[
 X_w=X^{\otimes n},\qquad (U_w)_{IJ}=u^{c_1}_{i_1j_1}\ldots u^{c_n}_{i_nj_n},
 \qquad \bar w=\bar c_n\ldots\bar c_1 ,
\]
where $X=F^N$. At the empty word we have $X_\emptyset=F$ and $U_\emptyset=1$. We use a category $D$ of planar partitions on these words, with the cups and caps for $c,\bar c$ and with horizontal reflection $a\to a^t$ giving $T_{a^t}=T_a^t$. Thus bending a row reverses and dualizes its word. We use $H_D(N,F)$ with defining relations $U_wT_a=T_a U_v$ for $a\in D(v,w)$.

\begin{defn}
An upward diagram $a:v\to w$ is one in which every input belongs to a through block and distinct inputs belong to distinct blocks. Write $D^\uparrow(v,w)$ for these diagrams and $c(v,w)=|D^\uparrow(v,w)|$. The downward diagrams are the reflections of the upward ones.
\end{defn}

We make the following assumptions on the diagrams.
\begin{enumerate}
\item Every diagram $v\to w$ can be cut at its through blocks, giving $ab^t$ with $a\in D^\uparrow(z,w)$ and $b\in D^\uparrow(z,v)$, where $|z|$ is the number of through blocks.
\item The only upward diagrams between words of equal length are identities. For each $w$ there are only finitely many upward diagrams with target $w$, counting all possible domains.
\end{enumerate}
In particular every diagram between different words of length $n$ factors through a shorter word. Upward diagrams compose among themselves without loops, since all the intermediate points continue to distinct through blocks in the second diagram.

The spaces to be computed in each example are
\[
 I_w=\sum_{\substack{|v|<|w|\\ a\in D^\uparrow(v,w)}} T_a X_v,\qquad
 K_w=I_w^\perp=\bigcap_{\substack{|v|<|w|\\ a\in D^\uparrow(v,w)}}\ker T_{a^t},
 \qquad Q_w=X_w/I_w .
\]
Here we use the dot product on the tensor basis. In particular $K_w=Q_w^*$ as vector spaces. All $3$ spaces are comodules and we have a comodule map $\rho_w:K_w\to Q_w$ given by inclusion followed by projection. We first use only the dimension condition
\[
 \sum_v c(v,w)\dim Q_v=N^{|w|}\qquad\text{for every }w .
\]

\begin{lem}\label{extensiondirect}
Assume the dimension condition and choose any vector space complements $E_v$ of $I_v$ in $X_v$. Then we have isomorphisms
\[
 \bigoplus_v\ \bigoplus_{a\in D^\uparrow(v,w)}E_v\ \longrightarrow X_w,
 \qquad (x_a)_a\to \sum_a T_a x_a .
\]
The summands other than the identity give $I_w$.
\end{lem}
\begin{proof}
Expand $X_w=E_w+I_w$ and apply the same procedure to the domains of the proper upward diagrams. The lengths strictly decrease and the upward diagrams compose, giving surjectivity. The dimensions agree by the dimension condition.
\end{proof}

A family of linear maps $f_w:X_w\to X_w$ is called natural if $f_wT_a=T_a f_v$ for every diagram $a:v\to w$ between the words under consideration. There is no tensor product condition on $f$. In particular we may take $f_\emptyset=0$.

\begin{prop}\label{extensionlift}
Assume the dimension condition. Every natural family on the words of length less than $n$ extends to the words of length at most $n$. The choices for the words $w$ of length $n$ are independent, and the differences between choices at $w$ are the composites
\[
 X_w\longrightarrow Q_w\longrightarrow K_w\longrightarrow X_w
\]
with arbitrary linear middle map. Thus a natural family through any degree extends to all words.
\end{prop}
\begin{proof}
Fix $w$ of length $n$. For each proper upward $a:v\to w$ prescribe $f_w(T_a x)=T_a f_v(x)$ on $x\in E_v$. By Lemma~\ref{extensiondirect} this defines $f_w$ on $I_w$. The same equations hold for all $x\in X_v$, by expanding $x$ with the lemma, composing upward diagrams and using naturality at the shorter words.

The transposed family $f_v^t$ is natural on the shorter words by reflection. Apply the same construction to prescribe $f_w^t$ on $I_w$. Equivalently we have prescribed $f_w$ modulo $K_w$ on all of $X_w$, by the downward equations $T_b f_w=f_z T_b$ for $b:w\to z$ proper downward. The $2$ prescriptions agree on $I_w$ modulo $K_w$, since
\[
 T_b T_a f_v=f_z T_b T_a .
\]
Indeed the composite is a diagram between shorter words times a power of $N$, which may be zero in $F$. Lift on $E_w$ arbitrarily. This proves the difference assertion. All other equations involving words of length $n$ follow by cutting the diagrams, so there is no further condition linking the choices.
\end{proof}

Let $C_n$ be the span in $H_D(N,F)$ of all coefficients of words of length at most $n$, with $C_{-1}=0$. The matrix coproduct makes each $C_n$ a subcoalgebra. We call the least $n$ containing the coefficients of a nonzero finite dimensional comodule its degree.

\begin{lem}\label{extensiondual}
The full linear dual of $H_D(N,F)$ is the space of natural families, via $(f_w)_{IJ}=f((U_w)_{IJ})$. Under the dimension condition we have an isomorphism
\[
 \bigoplus_{|w|=n} Q_w\otimes Q_w\longrightarrow C_n/C_{n-1},
 \qquad [e_I]\otimes[e_J]\to [(U_w)_{IJ}] .
\]
As a right comodule this gives $\dim Q_w$ copies of $Q_w$ for each such $w$.
\end{lem}
\begin{proof}
A functional on the free algebra is an arbitrary family of matrices, including its value at $1$. Naturality for a diagram tensored on both sides by identity strings says that the functional kills the diagram relations multiplied on both sides by arbitrary monomials. These products span the defining ideal.

In the displayed map inserting $T_a$ for a proper upward diagram on the column side reduces the length by $U_w T_a=T_a U_v$. On the row side use $T_a^t U_w=U_v T_a^t$. Thus the map is well defined and surjective. A functional vanishing on $C_{n-1}$ gives at length $n$ an arbitrary family of maps $Q_w\to K_w$, by Proposition~\ref{extensionlift}. Since $K_w=Q_w^*$ these separate the elements of the direct sum, proving injectivity also for infinitely many letters. The matrix coproduct gives the asserted coaction on the column index.
\end{proof}

The second condition in our method is the nonvanishing of $\rho_w$. This can be checked by finding $2$ tensors in $K_w$ with nonzero dot product.

\begin{thm}\label{extension}
Assume the dimension condition and $\rho_w\ne0$ for every word $w$. Then the following hold over $F$.
\begin{enumerate}
\item For all $v,w$ the maps $T_a$ with $a\in D(v,w)$ form a basis of $Hom(X_v,X_w)$.
\item The simple comodules are absolutely simple, indexed without repetition by the words $w$. They are
\[
 L_w=Im(\rho_w),\qquad \deg L_w=|w|,\qquad
 \dim L_w=rank\big((\,\cdot\,,\,\cdot\,)|_{K_w}\big).
\]
\end{enumerate}
If the hypotheses hold over every field, the integral algebra is free as an abelian group and the same diagram bases give all integral intertwiners.
\end{thm}
\begin{proof}
Choose the complements $E_v$ to contain a vector $y_v\in K_v$ with $\rho_v(y_v)\ne0$. For a fixed vector $x\in X_w$ write $x=\sum_a T_a x_a$ by Lemma~\ref{extensiondirect}. Suppose that a domain $v$ of maximal length among the nonzero components has length $n>0$. Choose $\lambda\in Q_v^*$ nonzero on the class of one of these components at $v$. Start with zero below degree $n$, prescribe
\[
 f_v(z)=\lambda([z])y_v
\]
and take zero at all other words of length $n$. Extend by Proposition~\ref{extensionlift}. On the one hand $f_w(x)=f(1)x=0$ by Lemma~\ref{extensiondual}. On the other hand
\[
 f_w(x)=\sum_{a\in D^\uparrow(v,w)}\lambda([x_a])T_a y_v\ne0
\]
by directness. Hence only the diagrams from the empty word occur, and these give independent fixed vectors. Bending the inputs gives the first assertion.

On $Q_w$ the functionals vanishing below degree $|w|$ induce every map from $Q_w$ into $L_w$. Thus every nonzero subcomodule contains $L_w$, and this image is absolutely simple since the action on it contains the full matrix algebra. Its degree is $|w|$. The independent choices at equal lengths distinguish the simples for distinct words of the same length. Every simple embeds into the right regular comodule by a nonzero row of its coefficient matrix. Take the least $n$ with image in $C_n$. By simplicity it embeds into $C_n/C_{n-1}$, hence has a nonzero projection to some $Q_w$ in Lemma~\ref{extensiondual}. This identifies it with $L_w$. The dimension formula follows from $K_w^\perp=I_w$.

Finally the dimension condition determines the dimensions of the $Q_w$ recursively, independently of the field. Each integral quotient $Q_w$ is finitely generated and commutes with base change. Comparing $\mathbb Q$ with all prime fields in Smith normal form shows it is free. The map of Lemma~\ref{extensiondual} on successive quotients is surjective integrally by the same diagram equations. Its kernel is zero over $\mathbb Q$, hence zero by freeness of the source. The filtration therefore splits additively. Any integral intertwiner belongs to the rational span of the diagrams. Independence modulo each prime rules out denominators in this expansion, proving the last assertion.
\end{proof}

\section{Free pairings and singletons}

Consider the following $4$ examples from the continuous list \cite{zero,list}. We use one self-dual letter in the orthogonal case and $2$ letters $+,-$ dual to each other in the unitary case. Write $\bar c$ for the dual of $c$. On one row we allow noncrossing pairs of dual letters, with the option of also allowing singletons of either color.
\[
 \renewcommand{\arraystretch}{1.22}
\begin{array}{|l|c|c|}\hline
 \text{Blocks}&1\text{ letter}&2\text{ letters}\\ \hline
 \text{Pairs only }(\varepsilon=0)&O_N^+&U_N^+\\ \hline
 \text{Pairs and singletons }(\varepsilon=1)&B_N^+&C_N^+\\ \hline
\end{array}
\]
Thus $C_N^+$ denotes the free unitary group with a fixed vector. In $H_D(N,F)$ the matrices $u^c$ satisfy
\[
 u^c(u^{\bar c})^t=(u^{\bar c})^tu^c=1
\]
for each letter $c$. For $\varepsilon=1$ we add $u^c\xi=\xi$, $\varphi u^c=\varphi$. As usual $X_w$ is the tensor product of the copies of $X=F^N$ indicated by $w$.

There are $2$ dimensions to keep track of. Put $Y=X$ for $\varepsilon=0$ and $Y=\ker\varphi$ for $\varepsilon=1$. Write $d=\dim Y$ and let $b$ be the rank of the dot product on $Y$. Thus
\[
 d=N-\varepsilon,\qquad
 b=\begin{cases}
 N&\varepsilon=0,\\
 N-1&\varepsilon=1,\quad N\ne0\text{ in }F,\\
 N-2&\varepsilon=1,\quad N=0\text{ in }F.
 \end{cases}
\]
Indeed $\ker\varphi=\xi^\perp$ and $\varphi(\xi)=N$. We will see that $d$ controls the sizes of the quotients $Q_w$, while $b$ controls the sizes of the simples.

\begin{lem}\label{ncquot}
Assume $b\geq2$. With $q_w=\dim Q_w$ we have $q_\emptyset=1$ and
\[
 q_{wc}=d q_w-
 \begin{cases}
 q_z&w=z\bar c,\\
 0&\text{otherwise}.
 \end{cases}
\]
Moreover $\sum_v c(v,w)q_v=N^{|w|}$ and the map $K_w\to Q_w$ is nonzero for every $w$.
\end{lem}
\begin{proof}
The upward diagrams are obtained by inserting singletons when allowed and cups on consecutive dual letters. Indeed, leaving the through strings in place, remove one singleton or innermost pair at a time. First divide out the singletons, replacing $X$ by $\overline X=Y^*$. We must now divide $\overline X^{\otimes |w|}$ by the insertions of the image of
\[
 r=\sum_{i=1}^N e_i\otimes e_i
\]
at consecutive dual letters. As a form on $Y$ this image is the restricted dot product.

Extend scalars to an algebraic closure. In $Y$ choose an isotropic vector outside the radical and a second vector pairing to $1$ with it. This is possible since the nonsingular quotient has dimension at least $2$. A homogeneous quadratic in $2$ variables has a projective zero, including when it vanishes identically. Complete to a basis of $Y$ and order the dual basis with the first $2$ letters $x>y$ ahead of the others. The projected cup has leading word $xy$ in lexicographic order. Replace $xy$ by the remaining terms with opposite signs at each allowed location. The reductions terminate and the only simultaneous reductions are disjoint, hence commute. Thus the words avoiding $xy$ at the prescribed places form a basis. When we append a letter to a normal word, the only forbidden endings are $xy$ at a new dual pair. Appending $x$ is always allowed, giving the recurrence.

Read the target word from left to right. At each step the unfinished pairs, including the strings destined to go through, form an ordered word $v$. At a new letter $c$ we can append $c$ to $v$, leave $v$ unchanged by a singleton if allowed, or delete its last letter if this is $\bar c$. Noncrossing forces the last unfinished string to close first. The paths ending at $v$ count $D^\uparrow(v,w)$. Giving $v$ weight $q_v$, the recurrence says that the total weight of its successors is $Nq_v$. This proves the sum formula.

Finally $K_w$ consists of tensors in $Y^{\otimes |w|}$ killed by the adjacent contractions at dual letters. The map to $Q_w$ has rank equal to that of the dot product restricted to $K_w$, since $K_w=I_w^\perp$. In the nonsingular quotient of $Y$ choose $a,a'$ with $(a,a')=1$. The annihilator of $(a')^\perp$ is $Fa'$, which meets $a^\perp$ trivially since $(a,a')=1$. Thus the $2$ hyperplanes are perfectly paired, and we can take $h,h'$ in them with $(h,h')=1$. Lift the $4$ vectors to $Y$. Alternating $a,h$ and alternating $a',h'$ give $2$ tensors in $K_w$ with dot product $1$.
\end{proof}

For $U_N^+$ the recurrence can be read on a path with vertices the integers and steps $+1,-1$. Only an immediate return gives a cup relation, the Temperley-Lieb relation on this bipartite graph. In particular $q_{++}=N^2$ and $q_{+-}=N^2-1$. For $C_N^+$ these values become $(N-1)^2$ and $(N-1)^2-1$, even when the all-ones vector belongs to its own orthogonal complement.

\begin{thm}\label{ncpartial}
For $O_N^+,U_N^+$ with $N\geq2$ and $B_N^+,C_N^+$ with $N\geq4$, over every field $F$, the maps
\[
 \{T_\pi\mid \pi\in D(v,w)\}
\]
form a basis of $Hom(X_v,X_w)$ for all words $v,w$. The conclusion also holds for $B_3^+,C_3^+$ in characteristic different from $3$.
\end{thm}
\begin{proof}
Cut a diagram across the through strings. Their order and colors give the intermediate word, and the parts above and below the cut are uniquely determined. Every diagram other than an identity between words of the same length has fewer through strings than this length. Lemma~\ref{ncquot} gives the dimension and nonvanishing conditions in Theorem~\ref{extension}. The elementary maps and their transposes give exactly the defining relations above, so the theorem applies.
\end{proof}

This recovers the free orthogonal case of \cite{positive} by a different argument. No decomposition of $X$ along the fixed vector is needed in the $2$ cases with singletons.

\begin{cor}\label{ncprefix}
In the range of Theorem~\ref{ncpartial}, for each nonempty word $w$, the quotient
\[
 R(w)=X_w\Big/\sum_{\substack{w=yz\\ |y|>0}} Fix(X_y)\otimes X_z
\]
has no nonzero fixed vectors.
\end{cor}
\begin{proof}
Choose complements $E_v$ of $I_v$ in $X_v$. In the direct sum of the spaces $T_a E_v$, with $a\in D^\uparrow(v,w)$, the denominator consists exactly of the summands for which $a$ starts with a nonempty closed part. This means that some initial segment of the outputs is a union of blocks with no through strings. Indeed, factor off this initial diagram. Conversely expand the fixed vector on the initial segment by Theorem~\ref{ncpartial} and decompose the remaining tensor by the direct sum formula.

Filter by the number of through strings. The spaces with at most $k$ through strings together span a subcomodule, since replacing $E_v$ by $X_v$ adds only terms with fewer through strings. Each successive quotient for $R(w)$ is therefore a direct sum of copies of $Q_v$ for the remaining diagrams, via the maps $T_a$. All these $v$ are nonempty. On $Q_v$ the functionals vanishing in lower degrees induce all maps to the image of $K_v\to Q_v$ by Theorem~\ref{extension}. This image is nonzero, so no nonzero vector is fixed. The same follows for $R(w)$ by the filtration.
\end{proof}

\subsection{Dimensions and the singular case}

Keep the hypotheses of Theorem~\ref{ncpartial}. Write $L_w$ for the image of $K_w\to Q_w$. We explain how to read its dimension from $w$. In the unitary case cut between every $2$ equal consecutive signs. The pieces are maximal alternating words. In the orthogonal case take the entire word as one piece.

\begin{lem}\label{ncruns}
If $w=w_1\ldots w_k$ is this decomposition, then
\[
 L_w=L_{w_1}\otimes\ldots\otimes L_{w_k}.
\]
For a single piece of length $m$ the dimension is that of the simple labeled by $m$ for $O_b^+$.
\end{lem}
\begin{proof}
No adjacent contraction is allowed across a cut. Thus both the common kernel and the quotient by insertions factor, as does the map between them. For a single piece the answer is the rank of the tensor product form on the common kernel of all adjacent contractions in $Y^{\otimes m}$.

Pass from $Y$ to $W=Y/(Y\cap Y^\perp)$. The kernel space maps onto the corresponding kernel space in $W^{\otimes m}$, since any linear section $W\to Y$ preserves the forms. The pairing factors through this surjection, so its rank is unchanged. Choose a basis of $W$ and its dual basis for the induced form. Use these bases alternately in the $m$ tensor positions, and in the opposite order for the second argument of the pairing. In both sets of coordinates the adjacent contractions are the usual dot products, and the pairing between the $2$ sets of coordinates is also the usual one. This gives exactly the rank calculation for $O_b^+$, even if the form on $W$ is alternating.
\end{proof}

Define the integer polynomials $U_j,C_j$ by
\[
 U_j(z+z^{-1})=z^j+z^{j-2}+\ldots+z^{-j},\qquad
 C_j(z+z^{-1})=z^j+z^{-j}.
\]
Suppose $F$ has characteristic $p>0$. We use the mixed digits of Sutton, Tubbenhauer, Wedrich and Zhu \cite{stwz}, as in \cite{positive}. Put
\[
 l=\min\{j\geq2\mid U_{j-1}(b)=0\text{ in }F\},\qquad
 p_0=1,\quad p_i=lp^{i-1}\quad(i\geq1).
\]
Thus $l=p$ if $b=\pm2$ in $F$. Otherwise $l$ is the order of $q^2$ for $q+q^{-1}=-b$ in $\overline F$, by the formula for $U_j$. This order is finite since $q$ belongs to a finite field.

\begin{thm}\label{ncdim}
For each piece of length $m$ write $m=\sum_i a_i p_i$ with $0\leq a_0<l$ and $0\leq a_i<p$ for $i\geq1$. Then
\[
 \dim L_w=\prod_{\text{pieces of }w}\ \prod_i U_{a_i}\big(C_{p_i}(b)\big).
\]
Here $b$ in the product is the ordinary integer rank. In characteristic zero the factor for a piece of length $m$ is $U_m(b)$.
\end{thm}
\begin{proof}
By Lemma~\ref{ncruns} we need only compute for $O_b^+$. The ranks commute with extension of scalars. Over an algebraic closure, use Bichon's equivalence \cite{bic} with quantum $SL_2$ for $q+q^{-1}=-b$, as in \cite{positive}. The fundamental object goes to $V$ of dimension $2$. In the convention of \cite{modular} the cap has matrix
\[
 J=\begin{pmatrix}0&1\\-q&0\end{pmatrix}
\]
up to a nonzero scalar, and the cup is proportional to $x\otimes y-qy\otimes x$ in the corresponding basis. Indeed the duality spaces are $1$-dimensional. Exactness transports the common kernel, the quotient and their image.

We recall the character calculation from \cite{modular}, now for arbitrary $m$. In weight $m-2r$, the common kernel of the caps is spanned by
\[
 \sum_{\#y(v)=r} q^{-inv(v)}v,
\]
where $inv(v)$ counts pairs of letters $y$ before $x$. This follows by adjacent swaps using $J$. Passing to the quotient $xy=qyx$ contributes a second factor $q^{-inv(v)}$. Put $s=q^{-2}$. Numbering the positions from the right, starting at $0$, gives
\[
 [t^r]\prod_{j=0}^{m-1}(1+s^jt)
 =s^{r(r-1)/2}\sum_{\#y(v)=r}s^{inv(v)}.
\]
Thus the weight survives if and only if this coefficient is nonzero.

For $s\ne1$, blocks of $l$ factors give $1-(-t)^l$. Grouping into blocks and applying the Frobenius map gives
\[
 \prod_{j=0}^{a_0-1}(1+s^jt)\prod_{i\geq1}\big(1-(-t)^{p_i}\big)^{a_i}.
\]
The same identity holds for $s=1$ by the Frobenius map alone. In the first product all coefficients from degree $0$ to $a_0$ are nonzero. For $s\ne1$ this follows from the Gaussian binomial formula since $a_0<l$, and for $s=1$ from $a_0<p$. Thus $r$ survives if and only if each of its digits is at most the corresponding $a_i$. Summing $z^{m-2r}$ gives the character $\prod_i U_{a_i}(C_{p_i}(z+z^{-1}))$. In characteristic zero all weights survive, since $q^2$ is either $1$ or of infinite order for the integer $b\geq2$.

These simple characters are monic polynomials of successive degrees $m$ in $z+z^{-1}$. Since the simples exhaust the list, the character map identifies the Grothendieck ring with $\mathbb Z[z+z^{-1}]$. Ordinary dimension on the $O_b^+$ side is therefore evaluation at $b$, the dimension of the fundamental object.
\end{proof}

For example, take $C_4^+$ in characteristic $2$. Here $d=3$, $b=2$, $l=2$. For the words of length $4$ starting with $+$ the sizes depend on the cuts as follows, up to reordering the lengths.
\[
 \renewcommand{\arraystretch}{1.22}
\begin{array}{|c|c|r|r|}\hline
 \text{Word}&\text{Lengths}&\dim Q_w&\dim L_w\\ \hline
 +-+-&4&55&2\\ \hline
 +-++&3,1&63&8\\ \hline
 +--+&2,2&64&4\\ \hline
 +---&2,1,1&72&8\\ \hline
 ++++&1,1,1,1&81&16\\ \hline
\end{array}
\]
The distinction between the $2$ dimensions occurs already at length $1$, where they are $3$ and $2$.

The program {\tt freesingletons.py} computes the $2$ dimensions by linear algebra in $192$ cases for the $4$ families. It also checks the coordinate identity for the $70$ diagrams in the exceptional example of $C_3^+$ in characteristic $3$ below.

\begin{cor}\label{ncnonsemi}
In positive characteristic each of the $4$ Hopf algebras in Theorem~\ref{ncpartial} has a nonzero fixed vector in some $X_w\otimes X_w^*$ killed by every invariant functional. In particular none is cosemisimple.
\end{cor}
\begin{proof}
If $b<d$ take a single letter and the fixed vector $\xi\otimes\xi$. The $2$ invariant forms are spanned by the cap and $\varphi\otimes\varphi$. Their values on this vector are $N$ and $N^2$, respectively, both zero in $F$.

Otherwise take a single piece $w$ of length $l-1$. By Lemma~\ref{ncquot} and Theorem~\ref{ncdim},
\[
 \dim K_w=\dim Q_w=\dim L_w=U_{l-1}(b).
\]
Thus $X_w=I_w\oplus K_w$ with $K_w$ absolutely simple. Let $e$ be the projection onto $K_w$ along $I_w$. By duality it gives a nonzero fixed vector. The invariant functionals evaluate on it as $Tr(fe)$ for $f\in End(X_w)$. But $efe$ is a scalar multiple of $e$, and $Tr(e)=0$ in $F$. Thus $Tr(fe)=Tr(efe)=0$. In either case the fixed line cannot split off.
\end{proof}

We now return to the cases with singletons. Suppose $p$ divides $N$. The fixed line has no invariant complement, and the natural comodule replacing it and its dual quotient is
\[
 W=\ker\varphi/F\xi .
\]
This is the same construction as for quantum permutations \cite{modular}. Here the Hopf subalgebra carried by $W$ has a particularly simple description.

\begin{prop}\label{ncdeleted}
Suppose $N\geq4$ and $N=0$ in $F$. For $B_N^+$ the coefficients of $W$ generate the universal Hopf algebra $B(G)$ preserving the induced form $G$ on $W$. For $C_N^+$ the coefficients of the $2$ copies of $W$ generate the Hopf algebra of $U_{N-2}^+$. In both cases the inclusion has a Hopf retraction, and the simple comodules of this subalgebra give all the simple comodules.
\end{prop}
\begin{proof}
Choose $\lambda$ with $\varphi(\lambda)=1$ and realize $W$ as the orthogonal complement of the nonsingular plane spanned by $\xi,\lambda$. In the order $\xi,W,\lambda$ the form and the matrices of the coaction are
\[
 M=\begin{pmatrix}0&0&1\\0&G&0\\1&0&(\lambda,\lambda)\end{pmatrix},
 \qquad
 u^c=\begin{pmatrix}1&a_c&t_c\\0&v_c&h_c\\0&0&1\end{pmatrix}.
\]
Thus $v_c$ coacts on the quotient and $(v_c)^t G v_{\bar c}=G$, $v_c G^{-1}(v_{\bar c})^t=G^{-1}$. These are the relations of $B(G)$ in the orthogonal case. In the unitary case choose dual bases for $W$ at the $2$ signs. The relations become those of $U_{N-2}^+$. Conversely the block diagonal matrices with entries $1,v_c,1$ preserve the full pairings and the fixed vectors. They give a retraction and prove there are no further relations.

Finally each $X_c$ has a filtration with factors $F,W,F$. Tensoring these filtrations shows that all composition factors of all words have their coefficients in the indicated subalgebra. This includes every $L_w$. Conversely a simple comodule over a Hopf subalgebra stays simple under its inclusion.
\end{proof}

For $B_N^+$ one can see the effect of characteristic $2$ directly. Suppressing the letter, besides the relations on $v$, the equation $u^tMu=M$ gives
\[
 a=-h^tGv,\qquad a^t=-v^tGh,\qquad 2t=-h^tGh.
\]
These suffice. Indeed $u$ is invertible by its triangular shape, so the left inverse $M^{-1}u^tM$ is also a right inverse. The first $2$ equations are both needed since the entries need not commute. In characteristic $2$ the form on $W$ is alternating, since $(x,x)=\varphi(x)^2$. In a symplectic basis the last equation now says
\[
 \sum_{i=1}^{(N-2)/2}[h_{2i-1},h_{2i}]=0 .
\]
Thus $t$ is a free algebra generator in this presentation. In odd characteristic the last equation eliminates $t$.

The lower bound $N\geq4$ in the singular case cannot simply be dropped.

\begin{prop}\label{ncexception}
For $B_3^+$ in characteristic $3$ the Hopf algebra is commutative. The crossing gives a fixed tensor of degree $4$ outside the span of the noncrossing partial pairings.
\end{prop}
\begin{proof}
The same matrix calculation applies with $\dim W=1$. Write $G=(g)$, where $g\in F^\times$. Then $v^2=1$ and the $2$ equations for $a$ give $hv=vh$. Since $a$ and $t$ are determined by $h,v$, the algebra is commutative. Thus the crossing tensor is fixed.

Take $(\lambda,\lambda)=0$, replacing $\lambda$ by $\lambda-(\lambda,\lambda)\xi/2$ if necessary, and let $z$ be the basis vector of $W$. The cup is
\[
 \xi\otimes\lambda+\lambda\otimes\xi+g^{-1}z\otimes z .
\]
In a relation among the $10$ partial pairings, prescribe $\lambda,\xi$ at the positions of one pair and $z,z$ at the other. Only the corresponding perfect matching contributes to that coordinate. Having eliminated the $3$ perfect matchings, prescribe $z,z$ at any $2$ positions and $\xi$ elsewhere to eliminate the $6$ one-pair terms. This leaves only $\xi^{\otimes4}$. Thus the $10$ tensors are independent, including the crossing.
\end{proof}

For the unitary stabilizer there is also a failure, even though we cannot use the same crossing.

\begin{prop}\label{ncexceptionu}
For $C_3^+$ in characteristic $3$ the noncrossing partial pairings do not span the fixed space for the word $++++----$.
\end{prop}
\begin{proof}
Keep the same basis. Now $v_+v_-=v_-v_+=1$, and the $2$ equations $(u^c)^tMu^{\bar c}=M$ give
\[
 a_c=-g h_{\bar c}v_c=-g v_c h_{\bar c}.
\]
Thus for each sign the coefficients on $\ker\varphi$ commute, since the only entries besides $0,1$ are $a_c,v_c$. In particular we may permute factors of the same sign on this subspace.

Let $D_{ij}$ denote $z\otimes\xi-\xi\otimes z$ placed at positions $i,j$ of equal sign $c$. This tensor transforms by $v_c$. Consequently the tensor
\[
 T=D_{12}D_{34}D_{57}D_{68}
\]
is fixed, since $v_+^2v_-^2=1$. The product means that the $4$ tensors occupy the indicated disjoint pairs of positions.

Write $[z_i z_j\ldots]$ for the coordinate with the indicated letters in the indicated positions and $\xi$ everywhere else. Every allowed diagram satisfies
\[
 [\lambda_1 z_3 z_6]=g\big([z_1 z_3 z_6 z_7]+[z_1 z_3 z_6 z_8]\big).
\]
Indeed, assigning degrees $0,1,2$ to $\xi,z,\lambda$, the cup is homogeneous of degree $2$. Only diagrams with $2$ pairs contribute. The pair from $3$ to $6$ must then be nested inside the pair from $1$ to $7$ or $8$. The formula follows from the coefficients of the cup. For $T$ the left hand side vanishes and the right hand side is $-g$, as desired.
\end{proof}

\section{Graph products and continuous series}

To pass from one matrix to several matrices we use graph products, as in Caspers and Fima \cite{cf} and in \cite{list}. There is a difficulty with the usual proof by irreducible comodules. Even when a tensor product contains a unique fixed line, this line need not split off. We will keep track of the quotient by the line.

Take a graph without loops and a Hopf algebra $A_i$ over $F$ at each vertex $i$. Form the free product of the $A_i$ and impose commutation of the algebras at adjacent vertices. The resulting algebra $A$ is a Hopf algebra, since the coproducts, counits and antipodes respect the commutations. Each $A_i$ embeds, by applying the counits elsewhere. Accordingly we can view an $A_i$-comodule as an $A$-comodule.

A shuffle interchanges consecutive letters at adjacent vertices. A sequence of vertices is reduced if no shuffles bring equal vertices together. Thus between any $2$ occurrences of the same vertex there must be a different vertex which is not its neighbor.

\begin{lem}\label{graphreduced}
Let $i_1,\ldots,i_s$ be a nonempty reduced sequence. Let $Z_j$ be an $A_{i_j}$-comodule with no nonzero fixed vector. Then $Z_1\otimes\ldots\otimes Z_s$ has no nonzero fixed vector over $A$.
\end{lem}
\begin{proof}
Put $A_i^0=\ker\varepsilon_i$. Multiplication gives a vector space decomposition
\[
 A=F1\oplus\bigoplus_{[i_1\ldots i_s]}
 A_{i_1}^0\otimes\ldots\otimes A_{i_s}^0
\]
over nonempty reduced sequences up to shuffles. The tensor identifications are unambiguous since shuffles preserve the order at each vertex. To see spanning, expand $A_i=F1\oplus A_i^0$ and multiply equal neighbors whenever possible. A product in $A_i^0$ stays in $A_i^0$.

For independence let $a\in A_i^0$ act on the displayed direct sum by placing $a$ on the left. If a factor at $i$ has only neighbors of $i$ before it, multiply by $a$ there instead. Such a factor is unique when it exists. This rule respects shuffles and gives the multiplication of $A_i^0$ by associativity. The actions for adjacent $i,j$ commute, since placing or multiplying a factor at $i$ does not change which factor at $j$ can be reached from the left. Extend by the identity action of the units. Applying the resulting action of a reduced product to $1$ recovers its tensor, as required.

Now write $\alpha_j$ for the coactions. The component of the tensor product coaction in the summand indexed by $[i_1\ldots i_s]$ is, up to the order of the factors, the tensor product of the maps
\[
 Z_j\longrightarrow Z_j\otimes A_{i_j}^0,\qquad
 x\to \alpha_j(x)-x\otimes1.
\]
Indeed, using $1$ anywhere gives a shorter product. Each of these maps is injective, whereas the indicated component vanishes on fixed vectors.
\end{proof}

Choose at each vertex a collection of finite dimensional comodules, called letters. For a word $w$ at one vertex write $V(w)$ for its tensor product, $I(w)$ for the fixed space, and put
\[
 J(w)=\sum_{\substack{w=yz\\y\ne\emptyset}} I(y)\otimes V(z),
 \qquad R(w)=V(w)/J(w).
\]
Here $V(\emptyset)=R(\emptyset)=F$. For a nonempty word this quotient removes all tensors starting with a fixed vector, including the fixed vectors of the whole word.

\begin{lem}\label{graphprefix}
For each nonempty $y$ one can choose a subspace $I_0(y)\subset I(y)$ so that
\[
 J(w)=\bigoplus_{\substack{w=yz\\y\ne\emptyset}}I_0(y)\otimes V(z).
\]
A basis of $I_0(y)$ can be taken from any given spanning list of $I(y)$. For a letter $e$ we then have an exact sequence
\[
 0\longrightarrow I_0(we)\longrightarrow R(w)\otimes V(e)
 \longrightarrow R(we)\longrightarrow0.
\]
If $Ext^1(F,V(z))=0$ at the vertex for every word $z$, including the empty word, then $R(w)$ has no nonzero fixed vector for $w\ne\emptyset$.
\end{lem}
\begin{proof}
Proceed by length. We have $J(we)=J(w)\otimes V(e)+I(we)$. Choose $I_0(we)$ complementary in $I(we)$ to its intersection with the first summand. This gives both formulas. In the last assertion the direct sum gives $Ext^1(F,J(w))=0$, so every fixed vector of $R(w)$ lifts to $I(w)$, whose image is zero.
\end{proof}

Write $f(w)=\dim I(w)$ and $b(w)=\dim I_0(w)$ for $w\ne\emptyset$, with $f(\emptyset)=1$. Taking fixed vectors in the direct sum gives
\[
 f(w)=\sum_{\substack{w=yz\\y\ne\emptyset}} b(y)f(z)
 \qquad(w\ne\emptyset).
\]
Thus we know the numbers $b$ from the local dimensions $f$. For example, if a letter $e$ has no fixed vector, then $b(ee)=f(ee)$ and $b(eeee)=f(eeee)-f(ee)^2$. Indeed, the only proper cut which can contribute is $ee|ee$, with a fixed vector on each side.

\begin{thm}\label{graphfixed}
Assume that at each vertex $R(w)$ has no nonzero fixed vector for every nonempty local word $w$. For any word on the graph, we can span the fixed space by inserting local fixed vectors and shuffling. Its dimension depends only on the graph and the local dimensions $f$.
\end{thm}
\begin{proof}
Read the word from the left, starting with the empty list. Keep a list of nonempty local words whose vertices form a reduced sequence. Fix bases of the $I_0(y)$ as above. At a new letter $e$ of vertex $i$, look for a word at $i$ followed only by words at neighbors of $i$. There is at most one such word, since the last occurrence of $i$ prevents $e$ from reaching any earlier one. If it exists, shuffle $e$ back to this word $w$ and append it there. Otherwise start a new word at the end, using $w=\emptyset$.

\begin{samepage}
Lemma~\ref{graphprefix} now gives $2$ possibilities.
\begin{enumerate}
\item Keep $we$ in the list.
\item Delete $we$, recording one of the $b(we)$ basis vectors of $I_0(we)$.
\end{enumerate}
\end{samepage}
The list stays reduced. Indeed, a deleted word cannot have been the only obstruction between equal vertices, since it commutes with every vertex to its right. We claim that the choices ending in the empty list give a basis of fixed vectors.

At any stage we have a filtration of the tensor product read so far. Its successive quotients are indexed by the choices made, and the quotient for the list $w_1,\ldots,w_s$ is
\[
 R(w_1)\otimes\ldots\otimes R(w_s).
\]
To extend it, tensor with $V(e)$ and perform the indicated shuffles, which are comodule maps. Apply Lemma~\ref{graphprefix} in the affected position, taking the recorded basis lines successively in the subobject $I_0(we)$, then the quotient $R(we)$. This proves the filtration assertion by induction.

We explain why each empty list actually gives a fixed vector upstairs. For every filtration step there is a comodule map from
\[
 V(w_1)\otimes\ldots\otimes V(w_s)
\]
to that step, inducing the natural projection onto the displayed quotient. Initially it is the identity. At a keep step tensor the old map with the identity and undo the shuffles on the source. At a deletion first insert the chosen vector of $I_0(we)\subset V(we)$ and then apply the same map. Its image lies in the required step because the vector projects to the prescribed line in $R(w)\otimes V(e)$. Thus the assertion holds without choosing any splitting of a comodule quotient.

For an empty list this map lifts $1$ to a fixed vector. All other quotients have zero fixed space by Lemma~\ref{graphreduced}. The lifted vectors are therefore independent and span, by successive projection in the filtration. The number of choices uses just the numbers $b$ and the graph.
\end{proof}

For instance take $2$ vertices $i,j$ carrying orthogonal matrices with no fixed vector and a unique fixed line in the square. In the word $ijij$ there is no way to finish with the empty list if there is no edge. Adding the edge gives one way, by closing the $2$ pairs across each other.

\subsection{The 12 continuous series}

We can now apply the classification of Mang and Weber \cite{mwn1,mwn2}, in the form of \cite{zero,list}. Read a row of signs as a walk on $\mathbb Z$ starting at $0$. The height of a step is its lower endpoint. For instance the signs $++-+--$ give the heights $0,1,1,1,1,0$. The vertex of a step is its height modulo $m$, using the whole line at $m=0$.

Pairs must have equal vertices. Rule $O$ allows any signs, rule $U$ asks for opposite signs and rule $T$ asks for opposite signs after multiplying the sign at height $r+jm$ by $(-1)^j$, with $0\leq r<m$. Singletons, when allowed, have arbitrary signs. Crossing pairs must have height difference in a set $\Lambda$, using either leg of each pair. The charge, or sum of the signs, must belong to $q\mathbb Z$, with $\infty\mathbb Z=\{0\}$.

Here is the list, with the vertex matrix needed in each case.
\[
\renewcommand{\arraystretch}{1.22}
\setlength{\arraycolsep}{4pt}
\begin{array}{|c|l|c|c|c|c|c|}\hline
 \text{Series}&\text{Blocks}&\text{Rule}&m&\text{Condition on }q&\Lambda&\text{Vertex}\\ \hline
 1&\text{Pairs}&O&>0&2m\mid q&\mathbb Z&O_N\\ \hline
 2&\text{Pairs}&T&>0&2m\mid q&\mathbb Z&U_N\\ \hline
 3&\text{Pairs}&T&>0&2m\mid q&\mathbb Z- m\mathbb Z&U_N^+\\ \hline
 4&\text{Pairs}&U&>0&q=\infty&\mathbb Z&U_N\\ \hline
 5&\text{Pairs}&O&0&q=\infty&\Lambda_A&O_N\\ \hline
 6&\text{Pairs}&U&0&q=\infty&\Lambda_A&U_N\\ \hline
 7&\text{Pairs}&U&0&q=\infty&\Lambda_A-\{0\}&U_N^+\\ \hline
 8&\text{Pairs and singletons}&O&>0&m\mid q&*&B_N^{(\Lambda)}\\ \hline
 9&\text{Pairs and singletons}&T&>0&2m\mid q&*&C_N^{(\Lambda)}\\ \hline
 10&\text{Pairs and singletons}&U&>0&m\mid q&*&C_N^{(\Lambda)}\\ \hline
 11&\text{Pairs and singletons}&O&0&q=\infty&*&B_N^{(\Lambda)}\\ \hline
 12&\text{Pairs and singletons}&U&0&q=\infty&*&C_N^{(\Lambda)}\\ \hline
\end{array}
\]
Here $q$ is a positive integer or $\infty$, counted as a multiple of every positive integer. Write $\mathbb Z_q$ for the cyclic group of order $q$, with $\mathbb Z_\infty=\mathbb Z_0=\mathbb Z$. Put $\Lambda_A=\mathbb Z-(A\cup(-A))$ for any set $A$ of positive integers closed under addition, possibly empty. A star allows any symmetric set $\Lambda\subset\mathbb Z$ invariant under translation by $m$. The superscript $(\Lambda)$ means classical for $0\in\Lambda$ and free otherwise. We use $U_N$ for $GL_N$ with its defining matrix and its dual. The stabilizers $B_N,C_N$ fix $\xi$ and the coordinate sum, and likewise in the free case.

For instance $m=1,q=2$ in series $1,2,3$ gives respectively $O_N,O_N^*,O_N^+$. In rule $T$ at $m=1$ the corrected signs alternate along the row.

\begin{thm}\label{graphcontinuous}
For $N\geq4$ the $12$ continuous series have reconstruction over every field $F$. The dimensions of their intertwiner spaces are independent of the field except possibly in characteristic $2$ in series $8,11$ with $0\in\Lambda$.
\end{thm}
\begin{proof}
Join distinct vertices $r,t$ when $t-r\in\Lambda$. Use a copy $x_r$ of the indicated matrix at each vertex and write $A$ for the graph product of the corresponding Hopf algebras. The letters at a vertex are the matrix and its dual. For classical vertices the hypothesis of Theorem~\ref{graphfixed} follows from Lemma~\ref{graphprefix} and the vanishing in Theorem~\ref{classicalext}. For free vertices it follows from Corollary~\ref{ncprefix}.

By Theorems~\ref{classicalfft} and~\ref{ncpartial} we have local spanning lists of pairs, with singletons in the last $5$ series. The pairs require opposite signs at unitary vertices, and crossings are allowed at classical vertices only. Theorem~\ref{graphfixed} gives exactly the rows satisfying these local rules, with crossings between different vertices allowed along the edges. Indeed insertion of a local row creates no crossing with the old row, and shuffles give only allowed crossings. Conversely remove singletons first, then choose a pair of shortest span. Each intervening leg belongs to a pair crossing this one. We can move the ends together by the edge flips and the flips at classical vertices. Removing the pair and iterating proves the assertion. The dimension statement for graph words follows from the local dimensions in Theorems~\ref{classicalranks} and~\ref{ncpartial} and Theorem~\ref{graphfixed}.

For $m>0$ extend the matrices from $0,\ldots,m-1$ by
\[
 x_{r+m}=x_r\quad(O,U),\qquad x_{r+m}=x_r^\vee\quad(T),
\]
where $\vee$ denotes the dual matrix. The shift $x_r\to x_{r+1}$ preserves the defining relations, since exchanging the defining and dual matrices is an automorphism at the unitary vertices. For finite $q$ the $q$-th power of the shift is the identity. Take the crossed product with a group-like $z$ of order $q$ implementing the shift, with infinite order at $q=\infty$. In this Hopf algebra put
\[
 a=x_0z,\qquad a^\vee=z^{-1}x_0^\vee.
\]
For a signed word $w=e_1\ldots e_s$ of heights $h_j$ and charge $\sigma(w)$ the coefficient formula reads
\[
 (a^w)_{IJ}=(x_{h_1}^{e_1})_{i_1j_1}\ldots
 (x_{h_s}^{e_s})_{i_sj_s}\,z^{\sigma(w)},
 \qquad x^+=x,\quad x^-=x^\vee.
\]
This follows by moving the powers of $z$ to the right, using the lower endpoint also on a downward step. The spaces $Az^i$ form a direct sum over the cyclic group, even when the characteristic divides $q$. Thus there are no fixed vectors unless the charge condition holds. When it holds we obtain the graph fixed space, the duality in rule $T$ making the required sign corrections.

All defining rows are therefore fixed by $a$, so $u\to a$ defines a Hopf map out of $H_D(N,F)$. Every fixed vector for $u$ remains fixed for $a$, and all the spanning vectors just found are prescribed for $u$. This proves equality. Bending legs gives the assertion for intertwiners.
\end{proof}

For the last $5$ series we can recover the whole graph from $u$. This will be useful over the integers.

\begin{prop}\label{graphcrossed}
For series $8$ to $12$ the preceding map gives an isomorphism
\[
 H_D(N,F)\simeq A\rtimes F[\mathbb Z_q],\qquad u=x_0z,
\]
using $\mathbb Z$ as the group at $q=\infty$. The same statement holds over $\mathbb Z$.
\end{prop}
\begin{proof}
The verification that $a=x_0z$ fixes the prescribed rows used only the local defining relations and shuffles, so the map exists also over $\mathbb Z$. Conversely work inside $H_D$ and put $v=u^\vee$. The rows of $2$ singletons with signs $+-$ and $-+$ give
\[
 (u\xi)_i(v\xi)_j=(v\xi)_j(u\xi)_i=1
\]
for all $i,j$. Thus all row sums of $u$ equal an invertible element $z$, with inverse the common row sum of $v$. It is group-like by the coproduct formula. The same sums hold for columns by $v^tu=u^tv=1$. At finite $q$ the row of $q$ positive singletons gives $z^q=1$.

Set $y_h=z^huz^{-h-1}$ for $h\in\mathbb Z$. Then $y_h^\vee=z^{h+1}vz^{-h}$, and both matrices have row and column sums $1$. The preceding coefficient formula holds with $u,y$ in place of $a,x$.

We may now prescribe any finite sequence of steps at arbitrary heights, in either direction. Start at $0$, walk to the beginning of each prescribed step in turn and return to $0$ at the end. Make every extra step a singleton. In the coefficient formula each such step disappears by its row sum, and the final power of $z$ is $1$. Thus every allowed pairing of the prescribed steps gives its relation on the $y_h$ alone.

In rule $O$ $2$ positive steps at height $h$ give $y_hy_h^t=1$, hence $y_h=y_h^\vee$. At $m>0$ take steps at $h$ and $h+m$ with opposite signs in rules $O,U$, and with equal signs in rule $T$. The pair gives $y_{h+m}=y_h$ in the first case and $y_{h+m}=y_h^\vee$ in the second. Finally for $t-h\in\Lambda$ take the crossing on
\[
 Y,\ Z,\ Y^\vee,\ Z^\vee,\qquad Y=y_h^\pm,\quad Z=y_t^\pm.
\]
Bending the last $2$ legs gives the flip, hence commutation of all entries of $Y$ with all entries of $Z$. This includes the classical vertex relations at $t=h$. We have recovered every relation of the crossed product, and $x_h\to y_h$ together with the common row sum gives the inverse.
\end{proof}

We can therefore track the integral lattice by using the vertex algebras.

\begin{cor}\label{graphintegral}
For $N\geq4$ the continuous series have reconstruction over $\mathbb Z$ except in series $8,11$ with $0\in\Lambda$. In these cases the Hopf algebra over $\mathbb Z$ has nonzero torsion killed by $2$. For any word the integral fixed space is
\[
 L+2L^{\rm sat},
\]
where $L$ is the diagram lattice and $L^{\rm sat}$ its saturation. The quotient by $L$ has unbounded exponent as the word varies. In particular there is a drop in rank in characteristic $2$.
\end{cor}
\begin{proof}
In the cases of constant rank, the integral span of each list of diagram vectors is saturated by Smith normal form. Any integral fixed vector belongs to this span over $\mathbb Q$ by Theorem~\ref{graphcontinuous}, hence over $\mathbb Z$.

In the exceptional cases the algebra at vertex $0$ is that of $B_N$. It embeds over $\mathbb Z$ by Proposition~\ref{graphcrossed} and the retraction of the graph product onto this vertex. This gives the torsion of Theorem~\ref{classicaltorsion}. The normal form in Lemma~\ref{graphreduced} works over $\mathbb Z$ as well, since the counits split. In a tensor product of augmentation ideals the torsion is generated by tensors with a torsion factor. Indeed, after killing those tensors we have the tensor product of torsion-free modules, hence a torsion-free module over $\mathbb Z$. Thus all torsion is killed by $2$, also after taking the crossed product.

It follows that twice any tensor in $L^{\rm sat}$ is fixed. Conversely any integral fixed tensor belongs to $L^{\rm sat}$, and reduces modulo $2$ to a diagram sum by Theorem~\ref{graphcontinuous}. Subtracting a lift gives an element of $2L^{\rm sat}$.

On the alternating word $(+-)^r$ every step has height $0$, so the tensor matrix is exactly $x_0^{\otimes 2r}$ and the lists are all partial pairings. The examples of Theorem~\ref{classicalfailure}, taking even tensor powers there, give quotients of unbounded exponent already on these words. In particular $L$ is not always saturated at $2$, proving the rank drop.
\end{proof}

The same alternating words detect a failure of cosemisimplicity for every prime, including the primes larger than $N$.

\begin{thm}\label{graphnosemi}
For $N\geq4$ none of the $12$ continuous series is cosemisimple in positive characteristic.
\end{thm}
\begin{proof}
Let $p$ be the characteristic. On $(+-)^r$ the fixed vectors and fixed covectors are given by the lists at vertex $0$, by Theorem~\ref{graphcontinuous} and duality. In particular the pairing between them is the ordinary dot product on the diagram span. If the Hopf algebra is cosemisimple this pairing must be nondegenerate in every degree, since every fixed line splits off.

For free vertices Corollary~\ref{ncnonsemi} gives a radical vector. Indeed the word $w$ in that proof can be taken alternating starting with $+$, so that $ww^*=(+-)^r$.

Suppose the vertex is classical. If $p\leq N$, take $r=p$ and form the alternating sum over the $p!$ pairings joining odd to even positions. On indices $i_1,\ldots,i_p$ at the odd positions and $j_1,\ldots,j_p$ at the even ones its value is
\[
 \det(\delta_{i_a j_b})_{a,b=1}^p.
\]
It is nonzero and supported on strings with exactly $p$ distinct indices. The product with any diagram vector is constant on each orbit of these strings under $S_N$. Each such orbit has size $N(N-1)\ldots(N-p+1)$ divisible by $p$, giving the required radical vector.

We can now assume $p>N$ and extend scalars to an algebraic closure, since the rank of the pairing does not change. With pairs alone set $W=X$, $d=N$. With singletons set $W=\xi^\perp$, $d=N-1$. In the second case orthogonally projecting to $W$ in each position kills the singletons and replaces each pair by
\[
 \sum_i e_i\otimes e_i-N^{-1}\xi\otimes\xi .
\]
Thus the pair tensors on $W$ belong to the original span by expansion, and it suffices to find a radical vector among them for the pairing on $W$. Choose an orthonormal basis of $W$. Identify tensors with endomorphisms of $W^{\otimes r}$ by putting the outputs in the odd positions and the inputs in the even ones. The dot product becomes $Tr(A^t B)$, and transposition preserves the lists.

At a unitary vertex the list consists of the permutations. Take $r=p-d+1$. The symmetrizer exists since $r<p$ and is nonzero. Its product with every permutation has trace
\[
 \dim S^rW=\binom{d+r-1}{r}=\binom{p}{r}=0\quad\text{in }F.
\]
At an orthogonal vertex the list also contains contractions. We use a symmetric tensor projection on which the contractions vanish. Choose $r$ by
\[
 d+2r-2=\begin{cases}p& d\text{ odd},\\ 2p& d\text{ even}.\end{cases}
\]
As $3\leq d<p$, we have $2\leq r<p$. Identify the symmetric tensors with homogeneous polynomials and put $Q=\sum x_i^2$, $\Delta=\sum\partial_i^2$. After symmetrizing apply the operator
\[
 H=\sum_{j=0}^{\lfloor r/2\rfloor}a_jQ^j\Delta^j,\qquad
 a_0=1,\qquad a_j=\frac{-a_{j-1}}{2j(d+2r-2j-2)}.
\]
Since $d+2r-2=0$ in $F$, the denominators are $-4j^2$, nonzero because $p$ is odd and $1\leq j<p$. For $f$ of degree $r-2j$ we have
\[
 \Delta(Q^jf)=Q^j\Delta f+2j(d+2r-2j-2)Q^{j-1}f.
\]
Hence $H$ projects onto $\ker\Delta$. The resulting endomorphism of $W^{\otimes r}$ belongs to the pairing span, since $\Delta$ is a scalar times contraction on symmetric tensors and multiplication by $Q$ is symmetrized cup insertion.

The map $\Delta:S^rW\to S^{r-2}W$ is surjective, being adjoint up to the invertible factor $r(r-1)$ to multiplication by $Q$ for the perfect symmetric tensor pairings. Thus the projection has positive rank
\[
 \binom{d+r-1}{r}-\binom{d+r-3}{r-2}
 =\frac{(d+2r-2)(d+r-3)!}{r!(d-2)!},
\]
which is zero in $F$. Composing on the left with any permutation leaves the projection unchanged. Every other pairing first contracts $2$ positions and so kills its image. This gives trace zero against the whole list and finishes the proof.
\end{proof}

\section{Noncrossing partitions with arrows}\label{arrows}

The multiplication of colors in a block plays an important role for the free reflection groups \cite{freeb,bbc}. For some of the other families only certain products make sense. For instance, to require alternation we can use an arrow between $2$ distinct points and its inverse. We develop the calculation for an arbitrary small groupoid $\mathcal G$, writing products in the order of travel. An identity arrow will be called a unit.

\begin{defn}\label{arrowdef}
Use the arrows of $\mathcal G$ as letters, with duality $g\to g^{-1}$. In $NC(\mathcal G)$ we take the noncrossing diagrams with the following rules on each block.
\begin{enumerate}
\item In a through block the upper and lower words, read from left to right, have defined and equal products.
\item In a block lying on one row the product is defined and is a unit.
\end{enumerate}
The words labeling a whole row are arbitrary. We write $A(\mathcal G)$ for the Hopf algebra defined by the matrices $u^g$ on $X$ and these diagram relations.
\end{defn}

Equivalently we go around each block, reversing and inverting the upper word, and ask for a unit. The starting point is immaterial. Capping $g,g^{-1}$ in a block cancels the arrows. For a cap between $2$ blocks, the remaining strings have mutually inverse products and concatenate to give a unit. An empty string here acts as the unit at the cut. This proves closure under composition by bending strings. Reflection in a horizontal line also preserves the rules.

The upward diagrams are generated, between identity strings, by the maps
\[
  1\to \sum_i e_i\quad\text{at a unit},\qquad
  e_i\to e_i\otimes e_i\quad\text{from }gh\text{ to }g,h .
\]
Indeed an innermost block missing the inputs is an interval. Remove a singleton, or merge $2$ consecutive legs of this interval. When all blocks meet the inputs their output parts are intervals in order, and we can merge again unless we have the identity. Cutting through blocks in an arbitrary diagram gives its factorization, with the common products as labels at the cut. Upward diagrams compose among themselves. In particular these maps and their transposes give the full presentation of $A(\mathcal G)$. The cups and caps for $g,g^{-1}$ give $S(u^g_{ij})=u^{g^{-1}}_{ji}$.

We need to count the upward diagrams with weights. Put $q(v)=\dim Q_v$, and let $b(v)$ be the dimension of the subspace $W_i(v)\subset Q_v$ spanned by classes of strings ending in $i$. This dimension is independent of $i$ by symmetry. Write $\varepsilon(g)=1$ at a unit and $0$ elsewhere. Put $d(v,g)=1$ if $v$ is nonempty and its last letter can be followed by $g$, and $0$ otherwise. We write $vg$ for appending the letter $g$, using parentheses for a product regarded as a single letter.

\begin{lem}\label{arrowcount}
For $N\geq4$ the initial values $q(\emptyset)=1$, $b(\emptyset)=0$ and the formulas
\[
 b(vg)=q(v)-d(v,g)b(v),\qquad
 q(vg)=N b(vg)-\varepsilon(g)q(v)
\]
give the dimensions over every field. The upward multiplicities satisfy
\[
 \sum_v c(v,w)q(v)=N^{|w|},
\]
with finitely many terms for each $w$.
\end{lem}
\begin{proof}
The relations defining $Q_v$ kill adjacent repetitions of an index at composable neighbors, and sums over one index at a unit. This follows from the $2$ upward generators. Grouping by the final index gives, with $d=d(v,g)$,
\[
 Q_{vg}=\left(\bigoplus_{i=1}^N Q_v/dW_i(v)\right)
             \big/ \varepsilon(g)\Delta(Q_v),
 \qquad \Delta(x)=(x+dW_i(v))_i .
\]
We prove simultaneously that distinct $W_i$ intersect in zero, starting with $W_i(\emptyset)=0$. An element $\Delta(x)$ supported on at most $2$ summands has $x$ in $dW_i(v)$ for at least $2$ unused indices. Thus $x=0$. This gives injectivity, the intersection assertion at the next stage and both recursions.

Append a leg $g$ to an upward diagram of domain $v$. It may start a new through block, or form a singleton if $g$ is a unit. The combined weight of these choices is
\[
 q(vg)+\varepsilon(g)q(v)=N b(vg).
\]
If $v=v'h$ and $hg$ is defined, it can also join the last through block, which may then be closed if $hg$ is a unit. Their weight is
\[
 q(v'(hg))+\varepsilon(hg)q(v')=N b(v'(hg))=N b(v),
\]
since $h$ and $hg$ have the same source. The list is exhaustive and disjoint. Indeed, deleting the last leg of a nonsingleton closed block exposes the remainder as the last through block. The weights therefore add up to $Nq(v)$. Induction from the empty diagram proves the formula.
\end{proof}

We can now apply Theorem~\ref{extension}. We record also how the dimensions of the simples depend on the word.

\begin{thm}\label{arrowthm}
Let $N\geq4$. The partition maps of $NC(\mathcal G)$ are a basis of the intertwiners over every field. The integral algebra is free as an abelian group. The simple comodules of $A(\mathcal G)$ are absolutely simple and indexed without repetition by all words $v$ of arrows. The simple $L_v$ is the image of $K_v$ in $Q_v$.
\end{thm}
\begin{proof}
It remains to check nonvanishing. In the positions of $v$ use alternately $e_1-e_2,e_3-e_4$ to form one pure tensor, and alternately $e_1-e_3,e_2-e_4$ to form another. Both are in $K_v$, by the description of the relations above, and their dot product is $1$. Thus the form on $K_v$ has positive rank, as required.
\end{proof}

To compute this rank we can first cut the word at all noncomposable neighbors. Indeed both $K_v$ and its form factor as tensor products over the pieces. For a composable piece consisting of $r$ units, write $a_r$ for the dimension of the simple of degree $r$ for $S_N^+$, computed in \cite{modular}. We need just $2$ more sequences, regardless of the groupoid.

Consider arrays on strings of $r$ indices, zero at neighboring equal indices, with sum zero in each position for fixed values of the other indices. Prescribe a left neighbor $i$ and optionally a right neighbor $j$, including them in the inequality tests and keeping them fixed in all sums. Write $b_r(i)$ and $c_r(i,j)$ for the ranks of the ordinary dot product on these spaces with one and $2$ prescribed neighbors, respectively. Thus $b_0(i)=1$ and $c_0(i,j)=1-\delta_{ij}$. By symmetry the numbers
\[
 b_r=b_r(i),\qquad c_r=\sum_j c_r(i,j)
\]
are independent of $i$. Only the cases $i=j$ and $i\ne j$ enter the sum.

\begin{prop}\label{arrowrank}
A composable piece with $t\geq1$ nonunit letters has simple dimension
\[
 N b_{r_0} c_{r_1}\ldots c_{r_{t-1}} b_{r_t},
\]
where $r_0,\ldots,r_t$ count the runs of units before, between and after those letters. In particular, if every letter is a nonunit the answer for this piece is $N(N-1)^{t-1}$ in every characteristic.
\end{prop}
\begin{proof}
Fix the indices at the nonunit letters. The conditions on $K_v$ impose no sum at these positions, so different choices give an orthogonal direct sum. For one choice we have a tensor product over the runs of units, with the indicated boundary conditions. Reversing the last or first run interchanges left and right. Ranks multiply for tensor products. Sum successively over the indices from right to left, using the constant row sums $c_r$.
\end{proof}

For instance put $f(a)=a-1$ if $a\ne0$ in $F$, and $f(a)=a-2$ otherwise, for integers $a\geq2$. This gives the rank on the sum zero hyperplane in $F^a$, since its orthogonal complement is the constant line. Thus
\[
 a_1=f(N),\qquad b_1=f(N-1),\qquad
 c_1=f(N-1)+(N-1)f(N-2).
\]
At $N=4$ and in characteristic $3$, a nonunit followed by a composable unit gives a simple of dimension $4$ inside a quotient of dimension $8$.

For the group $\mathbb Z$ with generator $g$ and unit $e$, the program {\tt arrows.py} checks the quotient recurrence on all $30$ nonempty words in $g,e$ of length at most $4$. It also computes the ranks for $ge^rg$, where the $2$ ends of the string of units are prescribed.

\section{Dimensions with prescribed neighbors}\label{arrowdimensions}

We now evaluate all the ranks in Proposition~\ref{arrowrank}. Write $D_0=\sqrt N$ as an ordinary real number. Use the polynomials $U_j,C_j$ of Theorem~\ref{ncdim} and choose $d^2=N$ in $\overline F$. For the digits in positive characteristic take
\[
 l=\min\{j\geq2\mid U_{j-1}(d)=0\},\qquad p_0=1,\quad p_i=lp^{i-1}\quad(i\geq1) .
\]
This is independent of the choice of square root. Writing $n=\sum_i n_i p_i$ in this base, put
\[
 E_n(x)=\prod_i U_{n_i}(C_{p_i}(x)).
\]
In characteristic zero put $E_n(x)=U_n(x)$.

\begin{thm}\label{arrowdigits}
For $N\geq4$ and $r\geq0$ the ranks without a prescribed neighbor and with one prescribed neighbor are
\[
 a_r=E_{2r}(D_0),\qquad b_r=E_{2r+1}(D_0)/D_0 .
\]
For the sum over the second neighbor we have
\[
 c_r=
 \begin{cases}
 E_{2r+2}(D_0)&N\ne0\text{ in }F,\\
 a_{r+1}+a_r&N=0,\ r+1\ne0\text{ in }F,\\
 a_{r+1}&N=r+1=0\text{ in }F .
 \end{cases}
\]
In the last $2$ cases $b_r=a_r$. These evaluations are integers since $E_n$ has the parity of $n$.
\end{thm}

\begin{proof}
The formula for $a_r$ is the simple dimension theorem of \cite{modular}. We recover it alongside the $2$ other formulas. We begin with $N\ne0$ in $F$, working over an algebraic closure. We explain a transfer of ranks for the Temperley-Lieb category $TL(d)$ of noncrossing pairings with loop value $d$. Take the objects $t$ of one parity up to $n$ of that parity. For a linear functor $Y$ from this category to finite dimensional vector spaces take the incoming images $I_t$, the outgoing common kernels $K_t$ and the quotients $Q_t$ as in Section~\ref{extensionsec}. Assume the upward direct sum of Lemma~\ref{extensiondirect} holds both for $Y$ and for the functor obtained by dualizing and reflecting diagrams.

\begin{lem}\label{ranktransfer}
On such functors the rank of $K_n\to Q_n$ is a fixed linear combination over $\mathbb Z$ of the dimensions $\dim Y_t$ for $t\leq n$.
\end{lem}
\begin{proof}
The direct sum properties pass to summands, by choosing complements separately. For any $2$ such functors the proof of Proposition~\ref{extensionlift} extends natural maps from lower levels, using the dual property for the target. Decompose a functor as a finite sum of indecomposables, possible by induction on total dimension. An indecomposable has dimension $1$ at its first nonzero level $j$. Indeed any projection there extends, and the kernels and images of a sufficiently large power split the functor. The same argument shows that $2$ indecomposables starting at $j$ are isomorphic, by extending inverse maps and applying the splitting to both composites.

Each first level occurs. Indeed the tensor functor on the $2$-dimensional space with cap matrix as in Theorem~\ref{ncdim}, with $q+q^{-1}=-d$ and cup the inverse matrix, has both direct sum properties. The quotient by cups has dimension $t+1$ by the relation $xy=qyx$, also for the reflected dual with an invertible parameter. The upward count is the number of paths from $0$ to $t$ by steps $\pm1$ staying $\geq0$, with length the target level. Weighting the endpoints by $t+1$ doubles the sum at each step. This proves directness by dimension. The weight $j$ summand of this functor starts at $j$, using weights $1,-1$ on $x,y$, so its decomposition contains a summand starting there.

Finally an indecomposable starting below $n$ has rank zero at $n$. Otherwise a rank one projection at $n$ killing $I_n$ with image in $K_n$ and zero at earlier levels would split it. Thus the desired rank counts the summands starting at $n$. Their multiplicity is obtained from the dimensions by a triangular system with diagonal $1$.
\end{proof}

Apply the linear combination to the weight spaces of the $2$-dimensional tensor functor. They are summands since cups and caps have weight zero. At level $t$ their dimension generating function is $(z+z^{-1})^t$, and the rank generating function at level $n$ is $E_n(z+z^{-1})$ by the adjacent swap and Gaussian binomial calculation in Theorem~\ref{ncdim}. In characteristic zero the roots of $q+q^{-1}=-d$ are $\pm1$ or have infinite order, since $N\geq4$. Hence the linear combination sends the list $x^t$ to $E_n(x)$ as a polynomial identity.

To use this result take the groupoid $\mathbb Z$ and write $g$ for a generator and $e$ for the unit. Use the following words at the given levels.
\[
 \renewcommand{\arraystretch}{1.22}
\begin{array}{|c|c|c|}\hline
 \text{Level}&\text{Word}&\dim X_w\\ \hline
 2r+1&g e^r&N^{r+1}\\ \hline
 2r+2&g e^r g&N^{r+2}\\ \hline
 0& (g^2)&N\\ \hline
\end{array}
\]
Here $e^r$ means $r$ consecutive units. For each parity the linear category of diagrams between these words is isomorphic to the corresponding part of the Temperley-Lieb category. Indeed, double the points and follow the boundaries of the blocks as in the fattening of \cite{modular}. In odd degree the $2$ leftmost legs, one on each row, are paired, and in even degree this holds at both extremes. Erase these strings. Conversely adding them to a pairing connects the marked ends to their counterparts, allowing the $2$ marked blocks to coincide simultaneously above and below. This gives exactly the arrow rules, including the single letter $(g^2)$ at level zero. The usual rescaling of a partition $\pi$ on $k$ inputs and $l'$ outputs by $b^{2|\pi|-k-l'}$, where $b^2=d$ and $|\pi|$ counts blocks, gives the linear category isomorphism by the loop formula of \cite{modular}. Erasing the permanent strings changes no loop count.

The upward counts and direct sums restrict to these words. Indeed each $g$ must belong to a through block and if the $2$ join, all intervening units lie inside that block or in closed blocks. Fattening preserves the upward condition since each through block produces $2$ through strings before erasure. Reflection gives the dual property. The ranks in the first $2$ lines are $N b_r$ and $N c_r$ by fixing the marked indices. The dimension lists are $D_0 D_0^t$ and $N D_0^t$, respectively. For the unmarked words $e^r$ at even levels $2r$ the same argument uses ordinary fattening without erasures, with dimensions $D_0^t$ and ranks $a_r$. Applying the polynomial identity gives the asserted answers when $N\ne0$ in $F$.

\medskip
Suppose now that $N=0$ in $F$. Fix the left neighbor $i$, and put
\[
 W=\{x\in X\mid x_i=0,\ \varphi(x)=0\},\qquad
 X=W\oplus F e_i\oplus F\xi,\qquad \xi=\sum_j e_j .
\]
Here $\varphi$ sums the coordinates. The form on $W$ is nonsingular and the last $2$ vectors are orthogonal to $W$, with Gram matrix $\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$. Denote by $P$ the orthogonal projection onto $W$, by $\gamma$ the contraction on $W$, and by $D:W\otimes W\to W$ the coordinatewise product followed by $P$. Use subscripts for the first place of a local operator and stars for adjoints. Set
\[
 T_r=\bigcap_{j<r}\ker \gamma_j\subset W^{\otimes r},
 \qquad M_0=0,\qquad M_r=D_r-M_{r-1}\otimes1
 \quad\text{on } W^{\otimes(r+1)} .
\]
We take $T_0=F$ and $M_0:W\to F$. Let $V_r$ be the array space defining $b_r(i)$.

\begin{lem}\label{anchor}
The map $P^{\otimes r}:V_r\to T_r$ is an isomorphism preserving the forms. Write $J_r$ for its inverse. For $r\geq1$ the space defining $c_r$ after taking the orthogonal sum over the last neighbor is parametrized by
\[
 x\in T_r,\quad y\in T_r\otimes W,\qquad \gamma_r y=M_{r-1}x .
\]
The array is given by
\[
 J_r x\otimes e_i+(J_r\otimes 1)y-J_r(M_r y)\otimes\xi ,
\]
where the final factor records the unrestricted neighbor.
\end{lem}
\begin{proof}
We have $V_0=F$ and $V_1=W$. To pass from $V_r$ to $V_{r+1}$ write an array as $(J_r\otimes1)y+J_r z\otimes\xi$ with $y\in T_r\otimes W$, $z\in T_r$. The remaining condition is that multiplication of the last $2$ positions gives zero. Multiplying the first term gives an array satisfying all the conditions for $V_r$ except possibly the last sum, since the earlier sums and neighboring inequalities are preserved. That sum is $J_{r-1}(\gamma_r y)$, since the $\xi$ in the last position of $J_r$ pairs to zero with $W$. Therefore $y\in T_{r+1}$ is necessary and sufficient for a unique correction $z$. Projecting the product to $W^{\otimes r}$ gives $D_r y-(M_{r-1}\otimes1)y=M_r y$ by induction, so $z=-M_r y$. This also proves $M_r(T_{r+1})\subset T_r$. Projection preserves the form since $\xi$ is orthogonal to $\ker\varphi$.

Allowing an unrestricted final neighbor adds the term $J_r x\otimes e_i$. Multiplying its last $2$ positions contributes $-J_{r-1}(M_{r-1}x)$ to the last sum, by the formula just proved for $J_r$, and zero to the projection since $P e_i=0$. The same correction $z=-M_r y$ therefore works exactly under the stated constraint, proving the parametrization.
\end{proof}

The array space without a prescribed neighbor lies in $(\ker\varphi)^{\otimes r}$. Its form factors through projection onto $W^{\otimes r}$, and the image lies in $T_r$ since summing an adjacent product gives the contraction. It contains $V_r$ before projection, hence maps onto $T_r$ by Lemma~\ref{anchor}. Thus $a_r=b_r$ is the rank on $T_r$. By the alternating dual bases of Lemma~\ref{ncruns} and Theorem~\ref{ncdim} we use the parameter $N-2=-2$ in $F$, hence the ordinary base $p$ digits of $r$ and evaluation at the integer $N-2$. This gives $E_{2r}(D_0)$ since $l=2$ and $C_2(D_0)=N-2$. It also gives $E_{2r+1}(D_0)/D_0$. This proves the assertion for one neighbor.

The second neighbor requires splitting off a further form. We give the calculation since the coefficient of this form can vanish.

\begin{lem}\label{anchorform}
For $r\geq1$ the form on arrays with the final neighbor unrestricted in Lemma~\ref{anchor} is isometric to the orthogonal sum of the form on $T_{r+1}$ and $-(r+1)$ times the form on $T_r$.
\end{lem}
\begin{proof}
We construct a section of the constraint on $y$. For $x\in T_r$ put
\[
 R_0=0,\qquad R_r x=D_r^*x-(R_{r-1}\otimes1)x-\gamma_r^* M_{r-1}x .
\]
The following identities on $W$ follow from $D(a,b)=ab+\gamma(a,b)(\xi-e_i)$, with $ab$ the coordinatewise product.
\[
 \gamma\gamma^*=-2,\quad \gamma D^*=0,\quad DD^*=3,\qquad
 D_2D_1^*=1+D^*D-\gamma^*\gamma .
\]
Indeed the projection on the $N-1$ remaining coordinates has entries $\delta_{jk}+1$. Its diagonal is constant, and squaring its entries gives $3\delta_{jk}+1$, proving the middle identities. Pairing the last identity on $a\otimes b,u\otimes v$ gives the sum of $a_j b_j u_j v_j$ plus $\gamma(a,u)\gamma(b,v)$ on both sides.

Write $t=M_{r-1}x$. We claim that $R_r x\in T_r\otimes W$ and $\gamma_r R_r x=t$. For $r=1$ this follows from $\gamma D^*=0$. For $r\geq2$ put $a=(M_{r-2}\otimes1)x$, so $t=D_{r-1}x-a$. Contractions before $r-1$ vanish by induction. At $r-1$ the result is $D_{r-1}x-a-t=0$ by the symmetry of the trilinear form $\langle D(u,v),w\rangle$. At $r$ the contraction of $(R_{r-1}\otimes1)x$ is $D_{r-1}x-a$. Indeed on expanding once the term with $R_{r-2}$ vanishes by $\gamma_{r-1}x=0$, and the cup followed by the neighboring cap gives the identity. Hence $\gamma_r R_r x=-t+2t=t$. Also
\[
 \langle R_r x,h\rangle=\langle x,M_r h\rangle
 \qquad(h\in T_{r+1}),
\]
by adjunction since all the inserted cups pair to zero.

We need the following bilinear identity, with primes denoting the quantities for $x'$.
\[
 \langle R_r x,R_r x'\rangle
 =(r+2)\langle x,x'\rangle-2\langle t,t'\rangle .
\]
At $r=1$ it is $DD^*=3$. To see the induction put $A=D_r^*x-\gamma_r^*t$ and $B=(R_{r-1}\otimes1)x$. The diagonal pairings are
\[
 \langle A,A'\rangle=3\langle x,x'\rangle-2\langle t,t'\rangle,\qquad
 \langle B,B'\rangle=(r+1)\langle x,x'\rangle-2\langle a,a'\rangle .
\]
Expanding $B'$ once, the identity for $D_2D_1^*$ and the adjunction above give, with $u=D_{r-1}x$,
\[
 \langle D_r^*x,B'\rangle
 =\langle x,x'\rangle+\langle u,u'\rangle
 -\langle u,a'\rangle-\langle a,u'\rangle .
\]
Indeed the cup in $B'$ gives the first subtraction and $R_{r-2}$ on the prefix gives the second. Since $\gamma_r B'=t'$, this yields $\langle A,B'\rangle=\langle x,x'\rangle-\langle a,a'\rangle$. Subtracting both cross terms proves the identity.

Finally write $y=R_r x+h$ with $h\in T_{r+1}$. The pairing in Lemma~\ref{anchor} is
\[
 \langle x,x'\rangle+\langle y,y'\rangle
 -\langle x,M_r y'\rangle-\langle M_r y,x'\rangle .
\]
For $y'$ with $\gamma_r y'=t'$ the adjunction becomes
$\langle R_r x,y'\rangle=\langle x,M_r y'\rangle-\langle t,t'\rangle$,
since the earlier contractions still vanish. Substitution gives
$\langle h,h'\rangle-(r+1)\langle x,x'\rangle$ as claimed.
\end{proof}

Taking ranks in this orthogonal sum gives the required formula for $r\geq1$. For $r=0$ we have $c_0=N-1=a_1+a_0$ when $N=0$ in $F$.
\end{proof}

For example, at $N=4$ in characteristic $2$, the ranks $c_r$ start with $3,2,6,2,6,4$. For odd $r$ the second summand of Lemma~\ref{anchorform} contributes zero to the rank. Thus at $r=1$ the word $g e g$ has simple dimension $4c_1=8$, whereas its quotient has dimension $20$.

The program {\tt neighbors.py} compares the formulas of Theorem~\ref{arrowdigits} with direct elimination for the $3$ ranks $a_r,b_r,c_r$ in $46$ cases, including $p\mid N$.

\section{Free families and congruences}\label{monfree}

We apply the arrow calculation to the $3$ noncrossing monomial families of \cite{list}. We retain the numbering of that list, where case $1$ consists of the continuous examples. Recall that the charge $\sigma(w)$ is the sum of the signs in a word $w$. For $k=\infty$ we use $k\mathbb Z=\{0\}$. We use $u^+,u^-$ for the fundamental matrix and its dual. Here are the rules on a single row, always with noncrossing partitions.
\begin{enumerate}
\setcounter{enumi}{1}
\item All blocks have even size and alternate in sign.
\item Each block has charge in $s\mathbb Z$ and the whole row has charge in $k\mathbb Z$, with $s\mid k$ and $2\leq s\leq\infty$.
\item Each block has constant height modulo $m$ and the whole row has charge in $k\mathbb Z$, with $k\mathbb Z\subset m\mathbb Z$. The height of a step in the walk of signs from $0$ is its lower endpoint, and $m=0$ means equality of heights.
\end{enumerate}
We start with the local rules. In case $2$ the groupoid has $2$ objects with exactly one arrow between any ordered pair of objects. In case $3$ the groupoid has one object and group $\mathbb Z_s$. In the first case let $a$ go from the first object to the second, and in the second let $a=1\bmod s$.

\begin{prop}\label{arrowlocal}
In case $2$ and in case $3$ with $k=s$, there is an isomorphism
\[
 H_D(N,F)\simeq A(\mathcal G),\qquad
 u^+\to u^a,\qquad u^-\to u^{a^{-1}} .
\]
This gives $K_N^{++}$ in the first case and the free reflection groups $H_N^{s+}$ in the second, including $K_N^+$ for $s=\infty$.
\end{prop}
\begin{proof}
A product of $a,a^{-1}$ is a unit exactly for even alternating strings in the first case and for charge zero modulo $s$ in the second. Hence the diagrams on signs are exactly the restriction of $NC(\mathcal G)$.

Each arrow $g$ has a nonempty spelling $w$ in these $2$ letters with defined product $g$. For such a spelling use the maps
\[
 j_w(e_i)=e_i^{\otimes |w|},\qquad p_w=j_w^t,\qquad p_w j_w=1 .
\]
In $A(\mathcal G)$ they exhibit $u^g$ as a summand of the tensor word $w$, so the map is onto. Conversely, in $H_D(N,F)$ the projection $j_w p_w$ is an intertwiner. Different spellings $w,w'$ of the same arrow give the same matrix on $X$ by the intertwiner $j_{w'}p_w$. Inflate each leg of an arrow diagram to its spelling, keeping the block intact. This is an allowed diagram on signs. Restricting to the indicated summands gives the original relation and proves the inverse map.
\end{proof}

A global charge condition adds a cyclic coordinate. We describe the algebra itself in order to see which simples survive. Use $z$ for the basis generator of $F[\mathbb Z_k]$, and put $|v|_s$ equal to the sum in $\mathbb Z_s$ of the letters of $v$.

\begin{thm}\label{arrowglobal}
In case $3$ the map
\[
 H_D(N,F)\longrightarrow A(\mathbb Z_s)\otimes F[\mathbb Z_k],
 \qquad u^\pm\to u^{a^{\pm1}}z^{\pm1}
\]
is injective. For $N\geq4$ the simples are 
\[
 L_v\otimes z^t,\qquad t\in\mathbb Z_k,\quad t\bmod s=|v|_s ,
\]
where $z^t$ denotes the one dimensional comodule with this coefficient. Their dimensions are those of $L_v$.
\end{thm}
\begin{proof}
The row relations give the map, and when $s=k$ injectivity follows by setting $z=1$. Suppose $s$ finite. In $H=H_D(N,F)$ put $\xi=\sum_i e_i^{\otimes s}$ and let $U$ be the tensor word on $s$ positive signs. The diagram $\xi\xi^t$ intertwines $U$. Comparing the $2$ sides at an index where $\xi$ has coefficient $1$ gives
\[
 U\xi=\xi y,\qquad \xi^t U=y\xi^t
\]
for a group-like $y$. This uses no division by $N$. The analogous negative word gives $y^{-1}$ since $\xi\otimes\xi$ on the $2$ opposite words is fixed. For finite $k$ the fixed tensor $\xi^{\otimes k/s}$ gives $y^{k/s}=1$. Finally the diagram taking $x\otimes b$ to $\xi\otimes x\,\xi^t b$, with $x$ on either sign and $b$ on the $s$ positive inputs, is noncrossing and allowed. It gives $u^\pm_{ij}y=yu^\pm_{ij}$.

Adjoin a central element $Z$ with $Z^s=y$. The extension is free of rank $s$ over $H$ and $Z$ is invertible. For any row $\pi$ of the local category with charge $ds$, we have
\[
 U_\pi\xi_\pi=\xi_\pi y^d,
\]
where $U_\pi$ is the tensor word on its signs. Indeed use the diagram with $\pi$ below and $|d|$ disjoint $s$-blocks of the appropriate sign above. Its upper functional is $(\xi^t)^{\otimes |d|}$ and takes the value $1$ on a basis tensor. The equation follows by evaluating there. Hence the matrices $u^\pm Z^{\mp1}$ satisfy the local relations. They define, together with $z\to Z$, a map from the displayed tensor product into the extension. The composite is the inclusion of $H$, proving injectivity.

The image is spanned by the coefficients of $X_v\otimes z^t$ for the indicated pairs. Indeed the signed generators satisfy the congruence, and spelling the letters of $v$ produces one lift of its charge. The element $y$ maps to $z^s$, so all lifts occur, with no adjustment needed for $s=\infty$. The ambient coalgebra is a direct sum of copies of $A(\mathbb Z_s)$ indexed by $t$. In each copy the coefficient spaces split further by total degree in $\mathbb Z_s$, since the local presentation is homogeneous. This puts exactly the listed simple coalgebras in the image.
\end{proof}

For the height rule take the discrete groupoid on $\mathbb Z_m$, with one unit at each height and no further arrows. Then $A(\mathcal G)$ is the free product of the quantum permutation algebras at these heights, since the elementary diagrams only use one height at a time. Write $P^r$ for the magic matrix at $r$. The shift by $1$ acts on this free product, and the inclusion $k\mathbb Z\subset m\mathbb Z$ makes this an action of $\mathbb Z_k$.

\begin{thm}\label{arrowheight}
In case $4$ there is an isomorphism
\[
 H_D(N,F)\simeq A(\mathcal G)\rtimes F[\mathbb Z_k],\qquad
 u^+\to P^0 z,\qquad u^-\to z^{-1}P^0 ,
\]
where $zP^rz^{-1}=P^{r+1}$. For $N\geq4$ the simple labels are arbitrary pairs $(v,t)$ of a height word and an element of $\mathbb Z_k$. If the maximal constant runs of $v$ have lengths $r_1,\ldots,r_l$, the dimension is $a_{r_1}\ldots a_{r_l}$.
\end{thm}
\begin{proof}
Moving all powers of $z$ to the right in a tensor word leaves the matrices $P^{h_i}$ in order, where $h_i$ is the height of step $i$, followed by $z^{\sigma(w)}$. Thus the row equations hold. The row sums of $u^+$ recover $z$, hence the map is onto.

For the converse apply the all-ones matrix intertwiner on one positive leg, as in the preceding proof at $s=1$. It gives a common row and column sum $z$, group-like, with the negative sums equal to $z^{-1}$. For finite $k$ the row of $k$ positive singletons gives $z^k=1$. Put $P=u^+z^{-1}$. To check its relations place any noncrossing partition on the positive legs of $(+-)^n$, with all negative legs singletons. Summing over the singleton indices gives the ordinary noncrossing fixed tensor equations for $P$. The pair, singleton and $3$-block give a magic matrix by bending, so duality gives $u^-=z^{-1}P$.

For $m>0$ take the word $(+-)\,+^m\,(+-)\,-^m$ and pair the first legs of the $2$ indicated parentheses, leaving every other leg a singleton. The heights are $0,m$. Summing out singletons gives
\[
 P(z^m P z^{-m})^t=1 .
\]
Thus $z^m P z^{-m}=P$. This supplies the inverse map by $P^r\to z^r P z^{-r}$. Finally the crossed product has the ordinary tensor product coalgebra, and the rank factors at all changes of height by Proposition~\ref{arrowrank} and its preceding observation.
\end{proof}

Together these descriptions give the following conclusion, including the primes dividing the orders of the scalar groups.

\begin{cor}\label{freemonresult}
For $N\geq4$ all $3$ noncrossing monomial families have the prescribed partition bases of intertwiners over every field. Their integral algebras are free as abelian groups and their simples are absolutely simple.
\end{cor}
\begin{proof}
For the charge and height rules the remaining scalar is $z^{\sigma(w)}$. Distinct powers indexed by $\mathbb Z_k$ are linearly independent in every characteristic. At degree zero Theorem~\ref{arrowthm} gives exactly the desired basis of fixed tensors, and bending gives all intertwiners. The algebra identifications and embedding above work integrally, so freeness follows from Theorem~\ref{arrowthm} and freeness of subgroups of free abelian groups. Absolute simplicity follows from the same theorem and the descriptions of the simple coalgebras.
\end{proof}

Let us also spell out how the small blocks fit into this calculation. This completes the list of Tarrago and Weber \cite{tw,twq}.

\begin{thm}\label{allfree}
For $N\geq4$ all noncrossing easy categories have a basis of partition maps over every field and over $\mathbb Z$. Their simple comodules over fields are absolutely simple. None of these Hopf algebras over a field of positive characteristic is cosemisimple.
\end{thm}
\begin{proof}
For the monomial examples use Corollary~\ref{freemonresult} and independence modulo every prime for the integral assertion. For pairs alone the noncrossing list gives $O_N^+,U_N^+$. Indeed in rule $T$ at $m=1$ the corrected signs alternate, and in rule $U$ a noncrossing pairing of opposite signs already pairs steps of equal height. Apply Theorem~\ref{ncpartial}.

For pairs and singletons use Proposition~\ref{graphcrossed} at $\Lambda=\emptyset$. The graph has no edges and the algebra before the shift is a free product of the vertex algebras. Give separate letters to the different vertices, retaining the local involution. This is the presentation by noncrossing singletons and pairs of dual letters on this larger alphabet. The proof of Lemma~\ref{ncquot} works verbatim, since only the test for successive dual letters enters either the reduction or the counting. Thus Theorem~\ref{extension} gives a basis and absolutely simple comodules labeled by arbitrary words on the larger alphabet. The dimensions are given by Theorem~\ref{ncdim}, cutting also at each change of vertex. The shift adds a label in $\mathbb Z_q$ since the coalgebra is a direct sum over that group. For the original signed words we use the height assignment of Theorem~\ref{graphcontinuous}. This gives exactly the desired basis when the charge is allowed, and the zero space otherwise.

The last assertion for the small blocks follows from Theorem~\ref{graphnosemi}. In the monomial cases the magic matrix of support projections generates a copy of the quantum permutation algebra. Indeed the diagonal of $u^+\otimes u^-$ carries this matrix, and setting both matrices equal to the universal magic matrix gives a left inverse, since all the prescribed diagrams are noncrossing. Now apply \cite{modular}.
\end{proof}

\subsection{Changing the dimension}

The congruence theorem of \cite{modular} says that for quantum permutations the comodule category in characteristic $p>0$ depends only on $N$ modulo $p$. We now extend it to the whole noncrossing list. We use tensor equivalences without requiring compatibility with the forgetful functors to vector spaces. The ordinary dimensions computed above can and do change under these equivalences.

\begin{thm}\label{changingsize}
Let $F$ have characteristic $p>0$, and let $M,N\geq4$ with $M=N(p)$. For every noncrossing easy category $D$ we have an $F$-linear monoidal equivalence
\[
 Comod(H_D(M,F))\simeq Comod(H_D(N,F))
\]
between the categories of finite dimensional comodules. The same holds for the categories of arrows of any fixed groupoid.
\end{thm}
\begin{proof}
For sizes $m,n$ in the given residue class, both at least $4$, let $A(m,n)$ be generated by rectangular matrices $Z^c$ of size $m\times n$ subject to
\[
 Z^w T_\pi^{(n)}=T_\pi^{(m)} Z^v,\qquad \pi\in D(v,w).
\]
Here the superscripts on the diagrams indicate the size. These algebras form a cogroupoid in the sense of Bichon \cite{bgal}. Indeed, composition through size $r$ sends $Z^c_{ij}$ to $\sum_k Z^c_{ik}\otimes Z^c_{kj}$, and the counits on the square algebras evaluate at identity matrices. Reversing products and sending $Z^c_{ij}$ to $Z^{\bar c}_{ji}$ with exchanged sizes respects the relations by turning the diagram through a half turn and dualizing the colors. The $2$ inverse identities are the rectangular cup and cap equations. By the connected cogroupoid theorem of Bichon \cite{bgal} it suffices to show that all $A(m,n)$ are nonzero.

For diagrams satisfying the dimension condition of Section~\ref{extensionsec} in both sizes, start with the identity on the empty word. Extend linear maps $f_w:X_w^{(n)}\to X_w^{(m)}$ commuting with all diagrams by the proof of Proposition~\ref{extensionlift}. The upward decomposition at size $n$ prescribes the restriction to incoming images. Its transpose at size $m$ prescribes the map modulo the downward kernels. These agree because composition through a deleted loop gives the same scalar $m=n$ in $F$. The result defines a functional on $A(m,n)$ by the coefficient rule of Lemma~\ref{extensiondual}, with value $1$ at $1$. This covers the arrow categories and all systems of free pairings with or without singletons on a dual alphabet.

For the other noncrossing categories we only need rectangular solutions in some nonzero algebra. In cases $2,3$ above use the rectangular arrow matrices for $a,a^{-1}$. Every required diagram is an arrow diagram, also when the total charge is further restricted. In case $4$ use the rectangular algebra for the discrete groupoid of heights. In the singleton cases of the continuous list use the rectangular free pairing algebra with singletons on the alphabet of the vertices, as in Theorem~\ref{allfree}. In the last $2$ constructions the shift of the letters acts by automorphisms, with the change to dual letters at the end of a period in rule $T$. Form its crossed product with the indicated cyclic group. It is nonzero since it contains the coefficient algebra. Use $Z^+=Y_0 z$, $Z^-=z^{-1}Y_0^\vee$ with $Y_0$ the rectangular matrix at height zero. Moving $z$ to the right in a one-row equation leaves a diagram equation on the indicated letters and the identity power of $z$. The duality relations allow bending also in rectangular sizes. This proves nonvanishing in every case.
\end{proof}

\section{Words, marks and support projections}

Let us turn to the monomial half of the classification. In the complex case one can check the fixed vector equation on the support of the vector and finish by positivity. We give an algebraic replacement for this last step.

Recall the description in \cite{list}. A monomial category contains the alternating block of size $4$. Give the blocks of a one-row partition distinct names from a countable alphabet, and read the row as a signed word in the free group $F_\infty$ on the alphabet. A relabeling acts on the names and can identify letters. It leaves the original blocks in place. The mark of a step $a^s$ after a prefix $Y$ uses the initial vertex of the positively oriented edge, namely
\[
 h=[Y]a^{-\delta(s)},\qquad \delta(+)=0,\quad\delta(-)=1 .
\]
Here brackets denote reading in the group. For an arc $a^s Z b^t$ the difference of the marked prefixes is
\[
 \Delta=a^{\delta(-s)}[Z]b^{-\delta(t)} .
\]
For a gap take successive visits to one block, cyclically. For a crossing take visits to different blocks which occur in cyclic order $a,b,a,b$, with possible intervening legs.

\begin{defn}\label{mondata}
The data $M,H_a,E_{ab}$ of a monomial category $D$ are obtained as follows, using all relabelings at every step.
\begin{enumerate}
\item Normally generate $M$ by the full readings of the rows of $D$.
\item Generate $H_a$ over $M$ by the differences at the gaps of $a$.
\item For every crossing of $a,b$ put $H_a\Delta H_b$ in $E_{ab}$, using any arc from $a$ to $b$. Include the reverse comparisons by inversion, and include $H_a$ in $E_{aa}$.
\end{enumerate}
In the last operation we take the union of the indicated sets.
\end{defn}

The membership theorem of \cite{list} says that a row belongs to $D$ if and only if its reading belongs to $M$, its gap differences to the corresponding $H_a$, and its crossing differences to the corresponding $E_{ab}$. In the orthogonal case one can use involutions and drop the signs. In the signed presentation this amounts to including all colorings of the uncolored rows, so in particular the same-sign pairs identify the $2$ matrices. This theorem concerns partitions and involves no choice of ground field.

Restrict to the free group $F_N$ on $a_1,\ldots,a_N$. Set
\[
 \Gamma_N=F_N/(M\cap F_N),\qquad
 \mathcal X_N=\{(i,g\bar H_i)\mid 1\leq i\leq N,\ g\in\Gamma_N\},
\]
where bars denote the images of the corresponding intersections with $F_N$. Write $i$ for $a_i$ on subgroup indices. Compare $(i,g\bar H_i)$ and $(k,h\bar H_k)$ when $g^{-1}h\in\bar E_{ik}$. This is independent of representatives. At each $g$ we have $2$ lists of marks, called stars,
\[
 x_i^+(g)=(i,g\bar H_i),\qquad
 x_i^-(g)=(i,g a_i^{-1}\bar H_i).
\]
On a signed string of indices $i$ write $g(i)$ for its reading, and $x_r(i)$ for the mark of step $r$, using the star of its sign at the vertex reached before that step.

\begin{defn}
Let $A$ be generated by $p_{xj}$ for $x\in\mathcal X_N$ and $1\leq j\leq N$. On each star the rows $(p_{xj})_j$ form a magic matrix. For compared marks $x,y$ impose $[p_{xj},p_{yl}]=0$ for every $j,l$. The group $\Gamma_N$ acts by left translation on marks and hence on $A$.
\end{defn}

Denote by $v_g$ the group elements in the crossed product, with $v_i=v_{a_i}$, and write $p_{ij}=p_{x_i^+(1)j}$. We have the following form of the presentation.

\begin{thm}\label{monpresent}
For every monomial category $D$ we have an algebra isomorphism
\[
 H_D(N,F)\simeq A\rtimes F[\Gamma_N],\qquad
 u^+_{ij}=p_{ij}v_i,\quad u^-_{ij}=v_i^{-1}p_{ij}
\]
over every field and over $\mathbb Z$. The coefficient on the signed strings $i,j$ is $p(i,j)v_{g(i)}$, where $p(i,j)=p_{x_1(i)j_1}\ldots p_{x_k(i)j_k}$ in the indicated order.
\end{thm}
\begin{proof}
We first recall the algebraic part of the substitution argument of \cite{list}. Write $p^s_{ij}=u^s_{ij}u^{-s}_{ij}$ and $v_i^s=\sum_j u^s_{ij}$. Cutting the alternating block gives
\[
 u^s_{ij}u^{-s}_{kj}u^s_{lj}=\delta_{i=k=l}u^s_{ij},\qquad
 u^s_{ij}u^{-s}_{ik}u^s_{il}=\delta_{j=k=l}u^s_{ij}.
\]
Multiply on the right by the opposite last entry and sum over $l$. Thus the first $2$ factors have zero product at unequal indices. The cups and caps now give magic matrices $p^s$, mutually inverse row sums $v_i^+,v_i^-$ and $u^s_{ij}=p^s_{ij}v_i^s=v_i^s p^{-s}_{ij}$.

Consider a gap $a^s Z a^t$ between successive visits to a block, with distinct end positions. Keep the outputs in $Z$ constant on blocks. For the inputs, prescribe one index per block of $Z$ meeting the exterior of the gap, and sum over one index per remaining block of $Z$. Denote the resulting sum of products by $W_Z$. The block $a$ does not occur in $Z$, so we can vary the end indices independently of $W_Z$. The rectangular intertwiner equation gives
\[
 u^s_{ij} W_Z u^t_{kj}=0\quad(i\ne k),\qquad
 p^{-s}_{ij}W_Z=W_Z p^t_{ij}.
\]
Indeed, bend the complementary row to the input side and prescribe the indices of its through blocks. If the end block is internal, multiply on the left by $p^s_{ij}$ to isolate its input $j$. Unequal end outputs $i,k$ give zero, proving the first identity. Multiplying on the left by $u^{-s}_{ij}$ and on the right by $u^{-t}_{kj}$ gives $p^{-s}_{ij}W_Zp^t_{kj}=0$ for $i\ne k$. Summing separately over $k$ and over $i$ identifies both sides of the second identity with $p^{-s}_{ij}W_Zp^t_{ij}$.

Return to outputs constant on blocks. Start with the sum over independent inputs and impose the equalities between successive visits to a block in order of increasing gap length. At the gap $a^s Z a^t$ all equalities internal to $Z$ already hold. Fix the exterior inputs and separate the sum according to the indices of the blocks meeting both $Z$ and the exterior. Each interior sum is then a $W_Z$ as above. If $j\ne j'$, its contribution vanishes, since
\[
 u^s_{ij} W_Z u^t_{ij'}
 =u^s_{ij}p^{-s}_{ij}W_Zp^t_{ij'}u^t_{ij'}
 =u^s_{ij}W_Zp^t_{ij}p^t_{ij'}u^t_{ij'}=0.
\]
Thus imposing the new equality leaves the sum unchanged. On an interval we may also prescribe one input at a single visit to each block meeting the exterior. In any smaller gap containing that visit, the block still meets the exterior, so its index can be kept fixed throughout.

For example, suppose that $aa^{-1}bcc^{-1}b^{-1}aa^{-1}bb^{-1}$ belongs to $D$. Take the gap from the second to the seventh position. The block $b$ meets the exterior, while $c$ lies entirely inside the gap. At outputs $i,k,m$ for $a,b,c$, respectively, keep input $l$ on $b$. We obtain
\[
 W_Z(l)=u^+_{kl}\left(\sum_d u^+_{md}u^-_{md}\right)u^-_{kl}=p_{kl}.
\]
The gap identity now reads $p_{ij}p_{kl}=p_{kl}p_{ij}$. In particular $u^-_{ij}W_Z(l)u^+_{ij'}=0$ for $j\ne j'$. Summing over $l$ at the start would have replaced $p_{kl}$ by $1$ and lost the commutation relation.

Applying the argument to the whole row gives $v_{[w]}=1$. Summing the gap identity over through inputs replaces $W_Z$ by $v_{[Z]}$, giving $[p_{ij},v_\Delta]=0$ for the end block $i$. Keeping one input $l$ at a visit to a crossing block $k$ inserts its translated projection before $v_{[Z]}$. Cancellation gives $[p_{ij},v_\Delta p_{kl}v_\Delta^{-1}]=0$ for the crossing arc. The circuit at a singleton follows from the full reading. These computations use only the displayed identities and finite sums. Closure under the operations of Definition~\ref{mondata} gives all the relations of the crossed product, since any auxiliary names can be sent back to the $N$ names fixing those already there.

Conversely the $2$ stars give the duality relations and the coefficient formula by moving the group elements to the right. Fix a row $\pi\in D$. At outputs constant on its blocks the group factor is $1$. A block has a single mark by the gap test, and crossing blocks give commuting projections. Sum over one input per block. Choose a block of shortest linear span. Every remaining block meeting its interior also meets its exterior, so crosses it. Thus the factors for the chosen block can be brought together, reduced to one and summed out. Repetition gives $1$.

Suppose now that $r$ is the first position violating constancy on a block, and let $q$ be the preceding visit to that block. Complete the output prefix through $r-1$ consistently on the whole partition. This changes none of the marks before $r$. First sum away the blocks entirely inside $(q,r)$, in order of shortest remaining span as above. Each remaining intervening block crosses the block at $q$, so its projection commutes with the one at $q$. Move the latter next to position $r$. By the consistent completion its mark is the row that the old index would use at step $r$. The actual row is a different row of the very same star, even for a negative step. The $2$ columns agree, hence the product is zero. This proves the fixed vector equation at every output. Bending gives all the relations, and the constructions are inverse on generators.
\end{proof}

Here is one application to all the monomial categories at once. The result uses the $2$ extra indices of \cite{positive} at a crossing, and just one at a gap.

\begin{thm}\label{monstable}
For every monomial category we have reconstruction and linear independence over every field and over $\mathbb Z$ whenever the total number of legs is at most $N$.
\end{thm}
\begin{proof}
Bend to a row of length $k$. The classical permutations give a unique expansion $f=\sum_\pi c_\pi\xi_\pi$ over all partitions, by triangularity on equality patterns. Subtract the terms in $D$ and take a remaining $\pi$ of maximal block count with nonzero coefficient. Give its blocks distinct output letters. At this output only refinements can contribute. Thus the diagonal test gives $g(i)=1$, proving the reading condition by distinctness of the names.

For any block with $2$ or more visits there is a spare letter. Pair the block letter with this spare. Collapse the spare back onto the original letter by relabeling, obtaining a map on marks. In $A$ use the identity rows off the pair. For the pair use
\[
 \begin{pmatrix}P&1-P\\1-P&P\end{pmatrix},
\]
where $P$ is chosen separately at each image mark. On each star the paired rows come from the same matrix. First take independent choices $0,1$. Different blocks still use disjoint sets of possible input letters, so only refinements can enter the equation. If the block visits $2$ different marks, switch one and leave the other unchanged. The coefficient on the recolored input is zero, a contradiction. This proves the gap condition.

At a crossing we have at least $2$ spare letters. Form $2$ pairs as above. If the $2$ corresponding marks are not compared, take $P=E_{11}$ at the first and $Q=E_{11}+E_{12}$ at the second, in $M_2(F)$, using identity rows elsewhere. This respects the comparisons since the collapse preserves them. Rotate first, if necessary, so the $2$ letters read in alternating runs starting with the first and ending with the second, ignoring the other blocks. Rotation preserves fixedness and the maximality condition, and translates both marks simultaneously. By the gap condition the matrices stay the same throughout all runs of their own letter. As in \cite{positive} the equation for $\xi_\pi$ alone would give
\[
 1=\sum_{U\in\{P,1-P\},\,V\in\{Q,1-Q\}}(UV)^s=Q+1-P,\qquad s\geq2 .
\]
Indeed $PQ=Q$, $P(1-Q)$ has square zero, $(1-P)Q=0$ and $(1-P)(1-Q)=1-P$. The discrepancy has an entry $1$ and cannot be killed by $c_\pi$. Thus all $3$ tests hold, a contradiction. This argument also works over $\mathbb Z$.
\end{proof}

\subsection{Colorings and their orbits}\label{colorsec}

We first take all comparisons, so $E_{ab}=F_\infty$ for all $a,b$. There is no restriction on the other $2$ parameters, apart from the stability conditions of \cite{list}. In particular the subgroup $H_a$ can depend on the letter $a$. To see what replaces permutations in this setting, write the $2$ stars as sets
\[
 S_g^+=\{x_i^+(g)\mid 1\leq i\leq N\},\qquad
 S_g^-=\{x_i^-(g)\mid 1\leq i\leq N\}.
\]
We use free group representatives, writing $a$ for a letter as well as its index, with the subgroups restricted to the given alphabet. The stars are unchanged on passing to $\Gamma_N$. Each contains one mark of each letter. A coloring of $\mathcal X_N$ by $1,\ldots,N$ is called proper if each star receives all $N$ colors.

Different stars can have marks in common. A color chosen at one place might seem to cause problems much later. We first describe how the stars fit together. In this calculation the comparisons $E_{ab}$ play no role.

\begin{lem}\label{colorstars}
Any $2$ distinct stars have at most one mark in common. In a walk, at the first visit to a mark $x$, every earlier mark sharing a star with $x$ belongs to the star used for this step.
\end{lem}
\begin{proof}
The stability theorem of \cite{list} says that an arbitrary naming $\nu$ of the marks, possibly with repetitions and with a different alphabet, induces a map on marks. In fact if $L(g)$ is the new reading of the walk from $1$ to $g$, the map is
\[
 (a,gH_a)\to (b,L(g)H_b),\qquad b=\nu(a,gH_a).
\]
$2$ representatives of a mark have their difference in $H_a$, so stability gives well-definedness. This map sends each $S_g^\pm$ into $S_{L(g)}^\pm$. For the minus sign use $L(ga^{-1})=L(g)b^{-1}$ for the name $b$ of the incoming edge. In particular $2$ marks of a star acquire the same mark if given the same name.

Take representatives of $2$ distinct stars at vertices $g,h$ of the free Cayley tree with distance as small as possible, allowing either sign for each representative. Translate so that $g=1$. If a common mark $x$ is missed by the geodesic from $1$ to $h$, change the name of $x$ alone, in turn to every letter. Both endpoint readings stay unchanged. Thus the stars agree at every letter, a contradiction. At the first traversal of $x$ the star of departure must likewise equal the initial star, since the path up to departure misses $x$. Minimality forces this to be the very first step. This proves the first assertion.

For the second, let $y$ be the earlier mark sharing a star with $x$. Give $x$ the letter of $y$, keeping every other name. The prefix before this step is untouched and the new mark of the step must be $y$. Thus $y$ belongs to the star used at this step.
\end{proof}

In particular the bipartite graph joining marks to the distinct stars containing them is a forest. Indeed take a walk visiting all the marks of a proposed cycle, and consider the last mark discovered on the cycle. Its $2$ neighboring marks on the cycle belong to its star of departure. By the first assertion of the lemma both intervening stars must be this same star. A cycle with only $2$ marks is excluded by the first assertion itself.

For a signed string $i$, denote by $\nu(i)$ the string of new letters, keeping the signs. Write $\lambda(i)$ for the partition recording equality of marks, which can be finer than equality of letters.

\begin{prop}\label{colororbits}
For $2$ index strings $i,j$ with the same signs, the following are equivalent.
\begin{enumerate}
\item $\lambda(i)=\lambda(j)$.
\item $j=\nu(i)$ for some proper coloring $\nu$ of $\mathcal X_N$.
\end{enumerate}
The condition $g(i)=1$ is constant on these classes.
\end{prop}
\begin{proof}
On the finite set of strings with prescribed signs, a proper coloring induces a permutation. Indeed the old letters can be recovered successively, since each step uses a bijection on its star. By stability we have $\lambda(i)\leq\lambda(\nu(i))$, and $g(i)=1$ implies $g(\nu(i))=1$. Going around the cycles of the permutation gives equality and the converse implication.

Now suppose the patterns agree. Prescribe the color $j_s$ at $x_s(i)$ for each $s$. This is consistent. It is proper on the visited marks, since giving $2$ of them in one star the same color would identify their new marks, by the calculation in Lemma~\ref{colorstars}. Continue the walk so as to visit all marks, for instance by taking successive trips out and back in the free tree. At a new mark all earlier neighbors lie on the current star, by the lemma. They use at most $N-1$ colors, so we can continue. This gives the required coloring.
\end{proof}

Here is the count, including the case when there are more blocks than letters. For $\pi\in D(\emptyset,\varepsilon)$ read the walk with different formal letters on different blocks. At the first visit $s$ to each block, let $c_s(\pi)$ be the number of earlier distinct marks on the star used for this step. Equivalently, try each earlier block at this position and count how many give back its old mark. This test takes place in the original alphabet of \cite{list}, before restriction to $N$ letters.

\begin{lem}\label{colorcount}
The number of strings $i$ with $\lambda(i)=\pi$ is
\[
 m_\pi(N)=\prod_{s\ {\rm first}}(N-c_s(\pi)).
\]
Every such string has $g(i)=1$. The pattern occurs if and only if $c_s(\pi)<N$ at each first visit.
\end{lem}
\begin{proof}
For any prefix realizing the required pattern, the earlier marks in its next star correspond exactly to those in the formal walk. Indeed we can name the formal marks by the actual letters and conversely the actual marks by the formal letters. Both namings send the current star into the corresponding star, so membership agrees. The argument works also at a negative step.

At an old block the prescribed mark is therefore available, and forces the next letter. At a new block exactly $c_s(\pi)$ letters are forbidden. This proves the count. If a prefix first fails to extend, it has all $N$ letters forbidden and contributes a zero factor. Finally the diagonal relation is preserved under naming.
\end{proof}

These counts give a basis and the precise primes at which the form becomes singular.

\begin{thm}\label{colorreconstruction}
For all monomial families with unrestricted crossings, reconstruction holds over every field and over $\mathbb Z$. The vectors
\[
 \eta_\pi=\sum_{\lambda(i)=\pi}e_{i_1}\otimes\ldots\otimes e_{i_k},
 \qquad \pi\in D(\emptyset,\varepsilon),\quad m_\pi(N)>0
\]
form an orthogonal basis of the fixed space for $\varepsilon$, with squared norms $m_\pi(N)$. In characteristic $p>0$ the Hopf algebra is cosemisimple exactly for $p>N$.
\end{thm}
\begin{proof}
The diagonal substitution forces every fixed vector to be supported on $g(i)=1$. For such an $i$, its coefficient equation in the presentation of Theorem~\ref{monpresent} is
\[
 f_i1=\sum_j p_{x_1(i)j_1}\ldots p_{x_k(i)j_k} f_j .
\]
Here the group element has disappeared. A proper coloring gives a character of the support algebra by $p_{xj}\to 1_{\nu(x)=j}$. Evaluating gives $f_i=f_{\nu(i)}$. By Proposition~\ref{colororbits} the coefficients are constant on the indicated patterns.

For $g(i)=1$ give the distinct marks of the walk distinct fresh names. This preserves the diagonal relation and the equality of marks within each block. As all crossings are allowed, the tests of \cite{list} give $\lambda(i)\in D(\emptyset,\varepsilon)$. Conversely for any $\pi$ in this set an assignment constant on its blocks preserves the diagonal relation and the required mark equalities. Equal marks have equal letters, so
\[
 \xi_\pi=\sum_{\substack{\rho\in D(\emptyset,\varepsilon),\ \rho\geq\pi\\ m_\rho(N)>0}}\eta_\rho .
\]
On the occurring rows this is a triangular change of basis with diagonal one. Thus every displayed indicator is fixed, integrally, and bending gives reconstruction.

Disjoint supports and Lemma~\ref{colorcount} give the Gram matrix. At $p>N$ all its diagonal entries are units. Conversely take the row
\[
 a_1a_1^{-1}\ldots a_Na_N^{-1}
\]
with distinct blocks. Every first visit uses the outgoing star at $1$, so the squared norm is $N!$. Proposition~\ref{gramcrit} gives the result.
\end{proof}

In particular the Haar matrix, when it exists, has entry $1/m_\pi(N)$ at $i,j$ with $g(i)=1$ and $\lambda(i)=\lambda(j)=\pi$, and zero elsewhere. For $H_a=F_\infty$ all stars coincide. The marks are the letters, $\lambda(i)=\ker i$ and we recover the falling factorial $(N)_{|\pi|}$ of the permutation calculation in \cite{positive}.

\subsection{Quantum permutations at a star}\label{starssection}

We now restore the parameter $E$. Each of the $2$ magic matrices at $1$ defines a map from the quantum permutation algebra. The point is to decide whether remote commutations can force additional relations on its image.

Call a star commuting if $E$ compares every pair of its marks. By ordinary permutation of the alphabet, at either star at $1$ the distinct pairs are either all compared or all uncompared. Translation gives the same alternative at all vertices of the corresponding sign. In terms of distinct letters $a,b$, the $2$ tests are
\[
 1\in E_{ab},\qquad ab^{-1}\in E_{ab}.
\]

\begin{thm}\label{starinjection}
At a commuting star at $1$ the entries of the magic matrix generate a Hopf subalgebra isomorphic to $F(S_N)$. At a noncommuting star at $1$ they generate a Hopf subalgebra isomorphic to $F(S_N^+)$. In both cases the inclusion splits as an algebra map on the support algebra $A$.
\end{thm}
\begin{proof}
The $2$ matrices are $(u_{ij}^+u_{ij}^-)$ and $(u_{ij}^-u_{ij}^+)$. Multiplying coproducts and using orthogonality in a column gives the magic matrix coproduct in both cases. At a commuting star the map from $F(S_N)$ is injective, since we can send every row of $A$ to the corresponding row of the ordinary permutation matrix of functions, using just the original letter.

Fix now a noncommuting star $S$ at $1$ with marks $x_1,\ldots,x_N$. In its component of the incidence forest remove the vertex $S$, leaving branches $B_a$ containing $x_a$. We claim that no mark of $B_a$ is compared to one of $B_b$ when $a\ne b$. Give every mark of $B_a$ the name $a$, for each $a$, keeping the original names elsewhere. Each $x_a$ is fixed, also in the incoming case. $2$ marks in a star of the same branch have the same image, so the entire branch maps to $x_a$. Comparisons are preserved under arbitrary naming by the crossing test of \cite{list}. Indeed in a witnessing row all visits to one block have the same mark, so naming is just a relabeling there. This also handles the full double coset $H_a\Delta H_b$, since the same relabeling sends each gap generator into the stabilizer of the renamed block. This would give a comparison of $x_a,x_b$, proving our claim.

Let $U$ be the universal magic matrix, reading the indices cyclically modulo $N$. For a mark $x$ of original letter $b$ put
\[
 p_{xj}\to \begin{cases}
 U_{a,j-b+a}&x\in B_a,\\
 1_{b=j}&\text{outside the component}.
 \end{cases}
\]
On $S$ we get $U$. On each other star in the component we get all cyclic shifts of a single row of $U$, which form a magic matrix with commuting entries. All comparisons are respected by the claim, and the other components are scalar. This proves injectivity by Theorem~\ref{monpresent}.
\end{proof}

We can now read $2$ necessary conditions from a single star.

\begin{cor}\label{starobstruction}
For $N\geq4$ a single noncommuting star excludes cosemisimplicity in every positive characteristic. For all monomial families cosemisimplicity in positive characteristic requires $p>N$.
\end{cor}
\begin{proof}
Subcoalgebras of cosemisimple coalgebras are cosemisimple. For a noncommuting star apply \cite{modular} when $N\geq4$. At $N\leq3$ the quantum permutation algebra coincides with $F(S_N)$ by the magic matrix relations. For the latter algebra the assertion follows from Maschke's theorem.
\end{proof}

There is a further restriction on the commutations between different stars. Write $x\sim y$ when $E$ compares the marks $x,y$. The relation is symmetric and includes equality. It need not be transitive.

\begin{prop}\label{starrectangles}
Each comparison of distinct marks $x\sim y$ lies in a rectangle $S\times T$ of comparisons, with $S,T$ stars containing $x,y$ respectively. If the distinct compared marks $x,y$ lie in the same component of the incidence forest, every mark of every star on the path from $x$ to $y$ is compared with every other such mark.
\end{prop}
\begin{proof}
Choose closest endpoints of edges marked $x$ and $y$ in the free tree. Either end of either edge can be used. Translate the first vertex to $1$. The geodesic between the vertices avoids both marks, by minimality. Thus we can give $x,y$ any $2$ names while keeping the endpoint readings fixed. Stability of the comparisons gives the rectangle on the stars of these edges at the chosen vertices.

For the second assertion, remove any star $S$ on the incidence path, with branches $B_a$ as in Theorem~\ref{starinjection}. We have $x\in B_a$ and $y\in B_b$ with $a\ne b$. Choose a shortest walk from a representative of $S$ to an endpoint of an edge marked $y$. Translate the start to $1$ and append the step marked $y$.

The first visit to any branch $B_c$ must depart from $S$. Indeed give the entire branch a single arbitrary name, leaving the other marks unchanged. The preceding walk is unchanged, and the new mark of this step is the mark of $S$ with the chosen name, by collapse of the branch. Thus the departure star contains all of $S$. By shortest choice of the walk, only the first step can depart from $S$. Consequently the walk misses $B_a$, since it meets $B_b$.

Now collapse $B_a$ to any name. The mark $y$ stays fixed, and we obtain $z\sim y$ for every $z\in S$. This holds at every star of the path, and also with the ends reversed. For $2$ different stars in path order, first replace $x$ by a mark of the earlier star. The later star is still on the path to $y$, so we can next replace $y$ by any of its marks. Finally $S$ itself is commuting, since we have obtained a comparison of the distinct marks of $S$ leading to $x,y$, by collapsing both branches to their original root letters. This proves the assertion.
\end{proof}

Thus when both kinds of stars are commuting, the support algebra has the following presentation. Take one copy of $F(S_N)$ for each distinct star, with the rows indexed by its marks. Identify common rows along the incidence forest and impose commutation of the copies for each pair of stars giving a rectangle of comparisons. There are no further relations, by the first assertion of Proposition~\ref{starrectangles} and the presentation of Theorem~\ref{monpresent}. In particular the row identifications and the commutations have different roles. The latter can connect even different components of the forest.

\section{The orthogonal families on trees}

There is a second way to combine permutations and a diagonal group. Instead of using the same permutation everywhere, we can change it as we walk on a tree. We explain this for the series of Raum and Weber \cite{rw}, in the form of \cite{zero,list}. Put
\[
 D_h=\langle \pi_r\mid 1\leq r\leq h\rangle,\qquad
 \pi_r=(a_1\ldots a_r a_r\ldots a_1)^2,\qquad h=1,2,\ldots,\infty .
\]
Here equal letters designate the same block, also on the second copy. At $h=1$ we have all noncrossing partitions with even block sizes. At $h=2$ we add $abbaabba$.

Recall the test for $D_h$. In the Cayley tree of the free product of copies of $\mathbb Z_2$, take one generator per block, starting the walk at the identity. The walk must close, and all visits to one block must use the same unoriented edge. Moreover for any $2$ crossing blocks the corresponding edges $e,f$ must satisfy
\[
 d(e,f)\leq h-2,
\]
where $d$ is the minimum distance between endpoints. At $h=1$ no crossing is allowed, and at $h=\infty$ the distance condition disappears. These are the word, gap and crossing conditions of \cite{list}. In particular the word between successive occurrences of the same block reads the identity.

We now use only $N$ generators. Write $W_N=\mathbb Z_2^{*N}$ with generators $a_i$, and $\mathcal T$ for its Cayley tree. For a string $i=i_1\ldots i_k$ let $g(i)=a_{i_1}\ldots a_{i_k}$, and write $e_1(i),\ldots,e_k(i)$ for the edges traversed. The edge from $1$ to $a_i$ will be denoted by $e_i$.

\begin{defn}
Let $A_h$ be the algebra generated by idempotents $p_{ej}$ with $e$ an unoriented edge of $\mathcal T$ and $1\leq j\leq N$. At each vertex the $N$ incident edges give the rows of a magic matrix. In addition
\[
 [p_{ej},p_{fl}]=0\qquad\text{if }d(e,f)\leq h-2
\]
for all colors $j,l$.
\end{defn}

Thus at $h=2$ we have a classical permutation at each vertex, the $2$ permutations at the ends of an edge agreeing on its color. At $h=\infty$ all the colors can be read simultaneously. For instance, part of a coloring at $N=3$ looks as follows, with the original edge names in black and the new colors indicated by the lines.
\begin{center}
\begin{tikzpicture}[x=1.45cm,y=.8cm]
\coordinate (a) at (-1,0); \coordinate (b) at (1,0);
\draw[blue,very thick] (a)--node[above,text=black] {$1$}(b);
\draw[magenta,very thick] (a)--node[above right,text=black] {$2$}(-2,1);
\draw[brown,very thick] (a)--node[below right,text=black] {$3$}(-2,-1);
\draw[brown,very thick] (b)--node[above left,text=black] {$2$}(2,1);
\draw[magenta,very thick] (b)--node[below left,text=black] {$3$}(2,-1);
\foreach \x/\y in {-1/0,1/0,-2/1,-2/-1,2/1,2/-1}{\fill (\x,\y) circle(1.7pt);}
\node[left] at (-2,0) {$\begin{pmatrix}1&2&3\\1&2&3\end{pmatrix}$};
\node[right] at (2,0) {$\begin{pmatrix}1&2&3\\1&3&2\end{pmatrix}$};
\end{tikzpicture}
\end{center}

Left translation of edges acts on $A_h$. Write $v_g$ for the group elements in the crossed product and $v_i=v_{a_i}$ for the generators. We need the following algebraic presentation, including its validity at the small primes.

\begin{thm}\label{treepresentation}
For every field $F$, and also over $\mathbb Z$, we have an algebra isomorphism
\[
 H_{D_h}(N,F)\simeq A_h\rtimes F[W_N],\qquad u_{ij}=p_{e_i j}v_i .
\]
For strings $i,j$ of length $k$, the corresponding tensor coefficient is $p(i,j)v_{g(i)}$ with $p(i,j)=p_{e_1(i)j_1}\ldots p_{e_k(i)j_k}$.
\end{thm}
\begin{proof}
For strings of length $r$ write $X_{ij}=u_{i_1j_1}\ldots u_{i_rj_r}$ and $Y_{ij}=u_{i_rj_r}\ldots u_{i_1j_1}$. In this calculation $X,Y$ are matrices. Successive cancellations by orthogonality give $XY^t=Y^tX=YX^t=X^tY=1$. The row $\pi_r$ asserts that
\[
 \sum_j X_{ij}Y_{kj}X_{lj}Y_{mj}=1_{i=k=l=m}.
\]
The transposed equation also holds, by taking the reflected diagram. Multiply on the right by $X_{mj'}$ and sum over $m$, and do the same for the transposed equation. This gives
\[
 X_{ij}Y_{kj}X_{lj}=1_{i=k=l}X_{ij},\qquad
 X_{ij}Y_{ik}X_{il}=1_{j=k=l}X_{ij}.
\]
In particular $X_{ij}Y_{ik}=0$ for $j\ne k$, by multiplying by $Y_{il}$ and summing over $l$. We have the analogous column assertion.

At $r=1$ these relations give zero products between distinct entries of each row and column, and $u_{ij}^3=u_{ij}$. Thus $p_{e_i j}=u_{ij}^2$ form a magic matrix, the row sums $v_i=\sum_j u_{ij}$ are involutions and $u_{ij}=p_{e_i j}v_i=v_i p_{e_i j}$. Consequently
\[
 p_{g e_i,j}=v_g p_{e_i j}v_g^{-1}
\]
is independent of the choice of endpoint, and the magic relations hold at every vertex. Moving all involutions to the right in a product gives the stated tensor formula.

Fix $i$ and abbreviate $P_j=p(i,j)$. Retracing the path gives $Y_{ij}=v_{g(i)}^{-1}P'_j$, with $P'_j$ the reversed product. For $r\leq h$ we have $P_jP'_k=0$ if $j\ne k$. Both families sum to $1$, so $P_j=P_jP'_j=P'_j$, and the $P_j$ are orthogonal idempotents. Every color projection on the path is a sum of the $P_j$, by summing over all other positions in order. Thus all projections along this path commute. Any $2$ distinct edges at distance at most $h-2$ occur on a path of length at most $h$ after translation, giving the required commutations.

Conversely, in the crossed product the displayed $u$ is orthogonal by the magic relations and $v_i p_{e_i j}=p_{e_i j}v_i$. For $r\leq h$, the product $P_j$ is a product of commuting idempotents. For fixed $j$, the products $p(i,j)$ and $p(k,j)$ are orthogonal if $i\ne k$. Indeed at the first differing step the $2$ edges are incident, with the same prescribed color. Move these $2$ factors together using commutation within each path. Applying the same argument to the reversed paths gives $X_{ij}Y_{kj}=0$ if $i\ne k$, since the reversed products are $v_{g(i)}^{-1}p(i,j)v_{g(i)}$. As $X_{ij}Y_{ij}X_{ij}=X_{ij}$, we get
\[
 X_{ij}Y_{kj}X_{lj}=1_{i=k=l}X_{ij}.
\]
Multiplication by $Y_{mj}$ and summation over $j$ give the equation for $\pi_r$. The generated category therefore acts by intertwiners. The constructions recover all generators in both directions.
\end{proof}

For a returning walk write $\lambda(i)$ for the partition recording equality of the actual edges traversed, ignoring the directions. This partition need not be the kernel of the original string. For example $i=121121$ traverses $3$ edges, the third being a translate of the first.

\begin{lem}\label{treeorbits}
The partitions $\lambda(i)$ of returning walks of length $k$ are the rows $\lambda\in D_\infty(k)$ whose trees have degrees at most $N$. The vectors
\[
 \eta_\lambda=\sum_{g(i)=1,\ \lambda(i)=\lambda}e_{i_1}\otimes\ldots\otimes e_{i_k}
\]
are the orbit indicators for rooted tree automorphisms on the returning walks. For $\pi\in D_\infty(k)$ we have $\xi_\pi=\sum_{\lambda\geq\pi}\eta_\lambda$, with the sum over these realizable rows.
\end{lem}
\begin{proof}
Giving the edges of a returning walk distinct formal names preserves the cancellations and gives a row in $D_\infty$. Conversely a finite rooted tree of maximum degree at most $N$ embeds into $\mathcal T$ by choosing distinct colors on the edges at each vertex. Given the starting vertex, these choices determine the embedding. Any $2$ such embeddings are carried to each other by a rooted tree automorphism, by matching the unused branches recursively. The partition determines the tree, since the spelling with distinct block names recovers it.

If a string is constant on $\pi$, applying the corresponding relabeling to the formal walk preserves return and sends all traversals of a given edge to traversals of a single edge. Thus $\pi\leq\lambda(i)$. Conversely, equal edges have equal original names, proving the formula.
\end{proof}

This yields the complete answer at infinity.

\begin{thm}\label{treeinfty}
For $D_\infty$ reconstruction holds over every field and over $\mathbb Z$. The vectors $\eta_\lambda$ form a basis of the fixed space. In characteristic $p>0$ the Hopf algebra is cosemisimple if and only if $p>N$.
\end{thm}
\begin{proof}
The diagonal substitution $u_{ij}=\delta_{ij}v_i$ forces each fixed vector to be supported on returning walks. A proper coloring of the entire tree gives a character of $A_\infty$ by putting each $p_{ej}$ equal to the indicator of color $j$ on $e$. On a returning path the group factor is $1$, so evaluating the fixed vector equation by this character equates the coefficients on the original and the recolored path. All rooted tree automorphisms arise in this way, by reading the original names after applying the automorphism. Thus the fixed vectors belong to the span of the $\eta_\lambda$. Conversely the triangular formula of Lemma~\ref{treeorbits}, applied to the realizable rows themselves, puts all $\eta_\lambda$ in the partition span over $\mathbb Z$. Bending gives reconstruction.

If the tree has $b_x$ children at vertex $x$, the squared norm of the indicator is the number of embeddings, namely
\[
 (N)_{b_1}\prod_{x\ne1}(N-1)_{b_x},\qquad (n)_r=n(n-1)\ldots(n-r+1),
\]
with $1$ denoting the root. The indicators are orthogonal. For $p>N$ the factors are units, giving cosemisimplicity by the Gram criterion of \cite{positive}. The star with all $N$ edges at the root has squared norm $N!$, proving necessity.
\end{proof}

This family is outside the group-theoretical list. Indeed $aabaab$ reads the identity but the visits to $a$ use different edges. Every group-theoretical category contains this row. The distinction holds already on the fixed spaces for $N\geq3$. In the walk $112112$ we can change the name of the edge used at steps $4,5$ from $1$ to $3$, keeping the other steps. The indicator for $aabaab$ changes. Thus cosemisimplicity for $p>N$ does not characterize the group-theoretical categories.

For completeness we give the general obstruction in this series.

\begin{prop}\label{treeobstruction}
For $h\geq2$, cosemisimplicity in positive characteristic requires $p>N$. For $h=1$ and $N\geq4$ there is no cosemisimplicity in positive characteristic.
\end{prop}
\begin{proof}
At $h\geq2$ all coarsenings of the row $11\,22\ldots NN$ belong to $D_h$, since the edges are incident at the root. Inclusion and exclusion give a fixed vector supported with coefficient one on all strings obtained by permuting these $N$ letters, and zero elsewhere. Every invariant functional is constant on this orbit, by the classical permutation test, hence kills the vector if $p\leq N$. This is impossible in a semisimple category.

At $h=1$ the magic matrix $(u_{ij}^2)$ gives a Hopf map from the quantum permutation algebra into $H_{D_1}(N,F)$. Sending $u$ to the universal magic matrix gives a left inverse. The conclusion follows from \cite{modular}, since subcoalgebras of cosemisimple coalgebras are cosemisimple.
\end{proof}

There is also a test at a single forbidden crossing, using only $2$ by $2$ matrices. This gives a range in which the characteristic plays no role. For a row in $D_\infty$, we draw the finite tree traced by its walk with distinct block names.

\begin{lem}\label{treeparallel}
Suppose $\pi$ is a realizable row with $2$ crossing edges $e,f$ at distance at least $h-1$. Suppose also that on adding a parallel copy of each of $e,f$ the maximum degree remains at most $N$. Let
\[
 x=\sum_{\lambda} c_\lambda\xi_\lambda
\]
be fixed for $D_h$, the sum running over realizable rows of $D_\infty$. If $c_\lambda=0$ on all strict refinements of $\pi$, then $c_\pi=0$.
\end{lem}
\begin{proof}
Rotate the row and the fixed vector so that on ignoring the other edges the cyclic sequence of $e,f$ starts with a run of $e$ and ends with a run of $f$. There are $s\geq2$ runs of each. Rotation preserves realizability and refinement.

Give the enlarged graph a proper coloring with $N$ colors, proceeding outwards from the root and assigning distinct unused colors at each vertex. The original tree with these colors embeds in $\mathcal T$, and we write $i$ for its returning walk. On $e$ allow the original color and the color of its parallel copy, with projections
\[
 P=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad 1-P .
\]
Extend this switch along the whole line of these $2$ colors through $e$, assigning $P$ to the original color on each edge of the line and $1-P$ to the other. The line leaves the original tree at both ends of $e$, by properness of the enlarged coloring. On $f$ do the same with
\[
 Q=\begin{pmatrix}1&1\\0&0\end{pmatrix},\qquad 1-Q .
\]
Outside these lines keep the original colors. The added parts of the lines are in branches disjoint from the original tree and from one another. Indeed a branch outside the tree attaches at a unique vertex, and at a common endpoint the new colors are distinct. Hence the minimum distance between edges on the $2$ lines is $d(e,f)$. This gives a representation of $A_h$ in $M_2(F)$, since each switch preserves the magic relations and no commutation between the switches is required.

Consider the fixed vector equation at $i$, with the group factor already equal to $1$. Every string $j$ contributing to the left hand side reads a walk on the enlarged graph, projecting onto the original walk by forgetting the parallel copies. If $j$ is constant on $\lambda$, it returns in $\mathcal T$ and its actual edge partition refines $\pi$. Indeed a path spelled in a properly colored graph projects from the Cayley tree wherever the spelling is defined. Cancelling adjacent identical colors erases backtracking, so equal Cayley edges map to equal graph edges. Thus $\lambda\leq\lambda(j)\leq\pi$. This leaves only the term $c_\pi$, as on the right hand side.

For $\xi_\pi$ we must choose the same color on every traversal of $e$, and likewise for $f$. Idempotence reduces the matrix on the left to
\[
 \sum_{U\in\{P,1-P\},\ V\in\{Q,1-Q\}}(UV)^s=Q+(1-P).
\]
Indeed $PQ=Q$, $(1-P)(1-Q)=1-P$, and both mixed products have square zero. Comparing the upper right entries with those of the identity times $c_\pi$ gives the result.
\end{proof}

The spare colors are available up to a degree depending on the height.

\begin{thm}\label{treerange}
Over every field and over $\mathbb Z$, reconstruction for $D_h$ in total degree $k$ holds in the ranges
\[
 k\leq 2N \quad (h=1),\qquad k<2N+4h\quad (2\leq h<\infty),
\]
where $k$ counts the points on both rows.\end{thm}
\begin{proof}
By Theorem~\ref{treeinfty} every fixed vector has a unique expansion in the $\xi_\lambda$ indexed by realizable rows of $D_\infty$. Subtract the terms belonging to $D_h$. If anything remains, take a row $\pi$ with nonzero coefficient and maximal number of blocks. Choose a forbidden crossing $e,f$ in it.

The shortest path containing $e,f$ has $d(e,f)+2\geq h+1$ edges, each crossed at least $4$ times. Indeed the cyclic alternation between the $2$ ends requires $4$ passages through each intermediate edge, and each visit to an end from the other end involves going out and coming back. Every other edge is used at least twice. For disjoint $e,f$, failure of the degree condition in Lemma~\ref{treeparallel} requires a vertex of degree $N$ on the path, hence at least $N-2$ additional edges. This gives
\[
 k\geq 4(h+1)+2(N-2)=2N+4h .
\]
Incident edges can occur here only at $h=1$. Then failure requires at least $N-3$ additional edges, giving $k\geq8+2(N-3)=2N+2$. Thus the lemma applies throughout the stated ranges, a contradiction.
\end{proof}

We can also say exactly where a finite height first differs from infinite height. Write $V_h(k)$ for the span of the vectors $\xi_\pi$ with $\pi\in D_h(0,k)$.

\begin{cor}\label{treefirst}
Let $1\leq h<\infty$ and $r=h+1$. Then $D_h(0,k)=D_\infty(0,k)$ for $k<4r$. At $k=4r$ the missing partitions are the $r$ distinct rotations of $\pi_r$. For $N\geq4$ we have
\[
 V_\infty(4r)=V_h(4r)\oplus\bigoplus_{j=0}^{r-1}F\xi_{\rho^j\pi_r}
\]
over every field $F$, and likewise over $\mathbb Z$, where $\rho$ rotates by one point.
\end{cor}
\begin{proof}
A forbidden crossing requires a path of at least $r$ edges. As in the preceding proof, in cyclic order we must pass from one end edge to the other at least $4$ times. Each end edge must itself be traversed at least $4$ times, since a visit from the opposite end requires going out and coming back. Thus $k\geq4r$.

At equality there are no other edges. Starting at an endpoint, the walk makes $4$ full traversals of the path, with no step to spare for a reversal in the interior. This gives $\pi_r$ up to rotation. Conversely, in this walk the end edges cross and have distance $r-2=h-1$. The turns, marked by equal consecutive letters, are spaced $r$ positions apart. A shift by $r$ merely reverses the names of the edges, so there are exactly $r$ rotations.

Finally, suppose a linear combination of these $r$ vectors belongs to $V_h(4r)$. It is fixed for $D_h$. All its rows are realizable and have $r$ blocks, so none strictly refines another. Doubling the $2$ end edges leaves maximum degree at most $4$. Lemma~\ref{treeparallel} applied to each row therefore kills every coefficient.
\end{proof}

For $h=2$ the program {\tt trees.py} counts $1744$ rows at height $2$ and $1747$ at infinite height in degree $12$. The missing rows are
\[
 (123321)^2,\qquad (122133)^2,\qquad (112332)^2.
\]
Here the digits are block names, renumbered in order of first appearance.

\section{Averaging on overlapping subtrees}

We now settle the cosemisimplicity question at all finite heights. We keep $2\leq h<\infty$ and $N\geq4$. Our first calculation is over $\mathbb Q$. We keep track of the denominators to deal also with the boundary prime $p=N$.

Give the edges of $\mathcal T$ the line graph distance, equal to $d(e,f)+1$ on distinct edges. Call a connected set of edges a clique if its diameter in this distance is at most $h-1$. Its projections commute in $A_h$. For a finite connected subtree $T$ write $\Omega(T)$ for the proper colorings with $N$ colors and $m(T)$ for their number. Rooting the subtree gives the product of falling factorials used above. In particular
\[
 m(T)/N\text{ is a unit in }R=\mathbb Z[1/(N-1)!]\qquad (T\ne\emptyset),
\]
since $T$ is a subtree of $\mathcal T$ and so has all degrees at most $N$. Thus every factor after the first is positive and smaller than $N$. The restriction of the uniform distribution to a connected subtree is uniform, by growing the tree one edge at a time.

\begin{defn}
For a finite connected subtree $T$ let $A(T)$ have one partition of unity by orthogonal idempotents per edge. At incident edges require different colors, meaning that the product at the same color is zero. Impose commutation at line graph distance at most $h-1$. On a clique $C$ this gives the algebra of functions on $\Omega(C)$, with primitive idempotents $b_c$ given by specifying every color.
\end{defn}

Indeed the products specifying colors sum to $1$, the improper products vanish, and evaluation at the proper colorings proves independence. At a full star the column sums follow since a proper coloring of the star is a permutation. Consequently $A_h$ is the direct limit over these subtrees.

\begin{lem}\label{cliqueam}
Order the edges by nondecreasing distance from a root vertex, breaking ties arbitrarily. When a new edge $e$ is added to a nonempty initial subtree $U$, its predecessors at line graph distance at most $h-1$ form a nonempty connected clique $S$. With $V=S\cup\{e\}$ we have
\[
 A(U\cup\{e\})=A(U)*_{A(S)}A(V)
\]
as algebras with unit.
\end{lem}
\begin{proof}
Use midpoints of edges in the metric tree. Their distances are line graph distances. All the older midpoints have depth at most that of $e$. For $x,y$ in the indicated ball take the shallower of their $2$ projections onto the root path of $e$, say that of $x$. From this projection the distance to $y$ is at most that to $e$, by depth. Thus $d_{\rm line}(x,y)\leq d_{\rm line}(x,e)$. The parent vertex of $e$ has an old incident edge, and the paths towards it give connectedness. All new relations are in $V$, proving the formula.
\end{proof}

We use Voiculescu's idea of freeness with amalgamation \cite{voic}. We give the algebraic construction of the trace from the conditional expectations in order to keep track of the denominators at each step.

\begin{lem}\label{treetrace}
There is a normalized trace $\tau$ on $A_h$ over $\mathbb Q$, uniform on every clique, obtained by successive free products over the intersections $S$ above. The functional $N\tau$ takes values in $R$ on the algebra over $R$.
\end{lem}
\begin{proof}
Start with the uniform trace on one edge. Suppose $U,V,S$ are as in Lemma~\ref{cliqueam}. Use the trace already constructed on $U$ and the uniform trace on $V$. Both restrict to the uniform trace on $S$. For either factor the trace preserving projection onto $B=A(S)$ is
\[
 E(x)=m(S)\sum_{c\in\Omega(S)}\tau(x b_c)b_c .
\]
This is a $B$-bimodule map by traciality and orthogonality. The copies of $B$ are embedded, since even the classical colorings on $S$ extend. The formula has coefficients in $R$ on words over $R$ by induction.

Write the $2$ factors as $B\oplus U^\circ$ and $B\oplus V^\circ$ by taking the kernels of their projections. Their amalgam is the direct sum of $B$ and the nonempty alternating tensors of these kernels over $B$. Indeed multiplication gives a spanning map by centering successive factors. For the inverse, on this direct sum group together each word not starting in $U^\circ$ with its extensions on the left by $U^\circ$. This identifies the space with the tensor product of $A(U)$ over $B$ with the words not starting in $U^\circ$, including $B$. Left multiplication gives an action of $A(U)$. Similarly we get the action of $A(V)$, agreeing on $B$. Apply the resulting representation to $1$ to recover the alternating tensors.

Keep the common trace on $B$ and put zero on all nonempty alternating tensors. This is a trace. For multiplication by an element of $B$ this follows from the bimodule structure. For a centered element of either factor, multiplication on either side of a reduced word of length at least $2$ leaves only words of positive length. At length one use the trace on that factor, or zero for different factors. These checks suffice since the factors generate. The new trace extends both old ones. Every clique lies in one factor, and its uniformity follows by induction. During centering only coefficients in $R$ occur, and $N$ times the final trace on $B$ has values in $R$. Continuing along the ordering proves the result.
\end{proof}

We come to the point of the construction. For a closed walk $w=(e_1,\ldots,e_k)$ write
\[
 t(w)_{j_1\ldots j_k}=\tau(p_{e_1j_1}\ldots p_{e_kj_k}).
\]
Here the $e_r$ need not be distinct. The walk can start at any vertex.

\begin{thm}\label{walktrace}
For every closed walk $w$ of length $k$, the tensor $Nt(w)$ belongs to the $R$-span of the vectors $\xi_\pi$ with $\pi\in D_h(0,k)$.
\end{thm}
\begin{proof}
In a clique let $T$ be the subtree visited by a nonempty walk. The tensor is $N/m(T)$ times the indicator that equal edges receive equal colors and incident distinct edges receive different colors. Expand the inequalities by inclusion and exclusion. Each enforced identification folds $2$ incident edges onto each other. Such a fold identifies their other endpoints and leaves a tree. Further prescribed incident identifications still concern incident or equal edges. In the resulting tree label each edge with a new letter. The walk is closed and traversals of one letter have the same edge. Distances can only decrease, so every resulting row is in $D_h$. The empty walk causes no difficulty.

Proceed by induction along Lemma~\ref{cliqueam}. Split a walk using both sides into cyclically alternating runs in $U$ and $V$, assigning the shared edges to either side. Each switching vertex lies in $S$, since the new leaf is the only edge of $V$ outside $U$ and its old endpoint belongs to $S$. Use the trace to start at a switch. Induct within this step on the number of cyclic runs, the walks in one side being known.

For a run $r$ from $x$ to $y$ with product $P_r$, choose a path $\lambda$ in $S$ from $y$ to $x$ visiting all its edges, allowing repetitions. With $P_\lambda(l)$ denoting its product at a string of colors $l$, we have
\[
 E(P_r)=\frac{m(S)}{N}\sum_l
 \big[N\tau(P_r P_\lambda(l))\big]\,P_{\lambda^{-1}}(l^{\rm rev}).
\]
Indeed the nonzero products on $\lambda$ are exactly the $b_c$, once each, and reversal does not change them.

The trace of the alternating product of the $P_r-E(P_r)$ vanishes. Expanding it expresses the required trace as a signed sum with at least one run replaced by its expectation. For each replaced run the bracket in the last formula is a closed walk tensor on one side. The remaining product follows a closed walk with the chosen runs replaced by paths in $S$. This walk has fewer runs, since each such path can be assigned to either side and consecutive runs on one side can be joined. If all runs are replaced it lies in $S$. Give the remaining trace the outside factor $N$. The sums over the $l$ contract the added paths with their reverses by nested caps. These operations preserve the partition span, by rotation, tensor product and composition. The only other coefficients are powers of $m(S)/N$ in $R$. This proves the induction.
\end{proof}

We use both rows and columns of the averaging matrix. The following distinction matters when the prime equals the size of the fundamental matrix.

\begin{thm}\label{treehaar}
For $2\leq h<\infty$ and $N\geq4$ we have reconstruction in every degree over every field of characteristic zero or characteristic $p\geq N$. In positive characteristic the Hopf algebra is cosemisimple if and only if $p>N$.
\end{thm}
\begin{proof}
Over $\mathbb Q$ put
\[
 H(Pv_g)=1_{g=1}\tau(P).
\]
For each tensor power write $U=u^{\otimes k}$ and $B=(H(U_{ij}))_{ij}$. By Theorem~\ref{walktrace} each row is the transpose of a fixed vector, hence a fixed covector by reflection. Thus $BU=B$, which on coefficients gives one invariance equation for $H$. Since $H(1)=1$, composing with the antipode gives a normalized integral of the opposite handedness. Their convolution equals each of them, so they coincide. Consequently $UB=B$ as well. In fact $B=B^t$. The columns of $B^t$ are prescribed fixed tensors, so $BB^t=B^t$. The left hand side is symmetric, giving the assertion.

By Lemma~\ref{treetrace}, $NH$ is defined over $R$, and both the rows and columns of $NB$ are in the partition span over $R$. These are identities of scalars and vectors over $R$. In particular no flatness of a Hopf algebra is required to reduce them. For $p>N$ we can divide by $N$. The averaging matrix fixes every invariant vector and has image in the prescribed span. The same row computation gives a normalized integral over $F$, and Proposition~\ref{treeobstruction} gives necessity.

Suppose $p=N$ is prime. From now on $NB_{ij}$ denotes the reduction of the single scalar $NH(U_{ij})\in R$. The entry $B_{ij}$ itself need not admit reduction. For $k>0$ fix a color $b$. For each $a$ the functional
\[
 L_a(z)=NH(p_{e_a b}z)
\]
has value $1$ at $1$ by uniformity on one edge and reduces to $F$. If $j_1=b$, column orthogonality at the first step gives
\[
 L_a(U_{ij})=1_{i_1=a}\,N B_{ij}.
\]
Thus for a fixed vector $f$, applying $L_{i_1}$ to its equation at $i$ gives
\[
 f_i=\sum_{j:\,j_1=b} NB_{ij} f_j .
\]
Indeed multiplication at the first row kills all terms with $j_1\ne b$. Hence $f$ is a linear combination of whole columns of $NB$, which proves the assertion also in this case.
\end{proof}

The last formula is useful even in dimension $N=5$. In characteristic $5$ the full average already has a forbidden denominator on a single edge. Fixing the first color removes it simultaneously in every positive degree.

Here is a calculation where the $2$ sides of an overlap do not commute. Take $h=2$ and $3$ consecutive edges $e,b,f$ on a path. Start at the vertex between $e$ and $b$ and read the closed walk
\[
 e\,e\,b\,f\,f\,b\,e\,e\,b\,f\,f\,b .
\]
The following picture shows the $2$ cliques and their intersection.
\begin{center}
\begin{tikzpicture}[x=1.65cm,y=.9cm]
\draw[rounded corners,draw=blue!70,fill=blue!7] (-.22,-.28) rectangle (2.18,.56);
\draw[rounded corners,draw=magenta!80,fill=magenta,fill opacity=.09] (.82,-.54) rectangle (3.22,.28);
\draw[thick] (0,0)--node[above]{$e$}(1,0)--node[above]{$b$}(2,0)--node[below]{$f$}(3,0);
\foreach \x in {0,1,2,3}\fill (\x,0) circle (2pt);
\node[blue] at (.5,.87) {$U$};
\node[magenta] at (2.5,-.87) {$V$};
\end{tikzpicture}
\end{center}
To put these edges first in the order $b,e,f$, root at $b$ itself, measuring depth from its midpoint in Lemma~\ref{cliqueam}. The same proof applies and both $e,f$ occur at depth one. The normalized integral over $\mathbb Q$ is unique, so this ordering gives the same moments on closed walks. Prescribe a color $s$ on $b$. Each excursion on an end edge must have a constant color different from $s$. Denote these $4$ colors in order by $i,j,k,l$ and put $a=1/(N-1)$. The corresponding entry of $Nt(w)$ is
\[
 a^3(\delta_{ik}+\delta_{jl})-a^4 .
\]
Indeed, over the idempotent for $s$ we have $2$ free partitions of unity with weights $a$. Expanding the alternating product of the $4$ centered entries gives the formula. Its sum over $i,j,k,l$ is $1$. In particular the simultaneous equality term $\delta_{ik}\delta_{jl}$ is missing. This term would use a crossing between the $2$ outer edges. At $h=3$ the $3$ edges are in one clique and the answer becomes $a^2\delta_{ik}\delta_{jl}$. The accompanying program {\tt overlap.py} evaluates the alternating moment by centering.

\section{Classification and remaining cases}

We first give the answer in the orthogonal case. Recall that $W$ is the free product of countably many copies of $\mathbb Z_2$. For a normal subgroup $R$ invariant under arbitrary relabelings, the group-theoretical category $P_R$ consists of the rows whose reading in $W$ belongs to $R$. These are the categories studied by Raum and Weber \cite{rwg}. The letter $R$ here denotes a subgroup, independently of the localization used above.

For background on finite dimensional Hopf algebras see Andruskiewitsch \cite{andrus}. In the case of $P_R$, let $\Gamma_N$ be the subgroup of $W/R$ generated by the first $N$ letters. When $\Gamma_N$ is finite, the Hopf algebra description in \cite{zero} uses the exact factorization of $\Gamma_N\rtimes S_N$ by its $2$ factors, with $S_N$ permuting the letters. For the associated bicrossed products in characteristic zero see Natale \cite{natale}.

\begin{thm}\label{orthresult}
Let $D$ be an orthogonal category and $N\geq4$. In characteristic $p>0$ we have
\[
 H_D(N,F)\text{ cosemisimple}
 \quad\Longleftrightarrow\quad
 p>N\quad\text{and}\quad
 \left\{\begin{array}{l}
 D=P_R\text{ for some }R,\quad\text{or}\\
 D=D_h\text{ with }2\leq h\leq\infty .
 \end{array}\right.
\]
Reconstruction holds over every field except possibly at $D_h$ with $2\leq h<\infty$ in characteristic $p<N$, in total degrees at least $2N+4h$.
\end{thm}
\begin{proof}
Use the classification of Raum and Weber \cite{rw}, in the form of \cite{zero,list}. The small blocks are covered by Theorems~\ref{graphcontinuous} and~\ref{graphnosemi}. For $P_R$ apply \cite{positive}, or Theorem~\ref{colorreconstruction} with one star. There remain $NC$, its even total length part $NC_{ev}$, and the $D_h$.

The first $2$ cases are case $4$ of Theorem~\ref{arrowheight} with $m=1$ and $k=1,2$ respectively. In both, the permutation factor excludes cosemisimplicity by \cite{modular}. The case $D_1$ is case $3$ with $s=k=2$, so Corollary~\ref{freemonresult} and Proposition~\ref{treeobstruction} apply. The other heights are covered by Theorems~\ref{treeinfty}, \ref{treerange} and~\ref{treehaar}.
\end{proof}

In particular the question in \cite{positive} about the necessity of the group-theoretical condition has a negative answer. The first new example is generated by the $4$-block and $abbaabba$. Its local permutations commute at a vertex, with no commutation imposed between disjoint edges.

We record $2$ extensions to colored families. The first, following Gromada \cite{global}, is obtained by keeping only certain total charges. Let $D$ be orthogonal and let $D^{(q)}$ consist of its rows colored arbitrarily with total charge in $q\mathbb Z$, including charge zero alone at $q=\infty$.

\begin{prop}\label{globalcolors}
For $N\geq4$ the cosemisimplicity classification of Theorem~\ref{orthresult} holds unchanged for $D^{(q)}$, with the test made on $D$. Reconstruction passes from $D$ to $D^{(q)}$ in each total degree.
\end{prop}
\begin{proof}
Use $u^+\to v z,\ u^-\to v z^{-1}$ in the tensor product of the orthogonal algebra with the group algebra of $\mathbb Z_q$, with $z$ its generator and $v$ the orthogonal matrix. The scalar separates charges. In allowed degrees the test reduces to the uncolored one. This proves reconstruction whenever known for $D$. For cosemisimple $D$ in the list all Gram pairings are perfect, hence so are the restricted ones. For a continuous $D$ the obstruction in Theorem~\ref{graphnosemi} is on an alternating word. For the other negative cases, if $p\leq N$ use Corollary~\ref{starobstruction}. For $NC,NC_{ev},D_1$ both stars remain noncommuting since there are no crossing rows. Thus the obstruction applies for every $p$.
\end{proof}

The second extension allows a graph of permutations. Fix $m\geq0$, $q\mathbb Z\subset m\mathbb Z$ and a symmetric subset $\Lambda\subset\mathbb Z$ invariant under translation by $m$. Use the following $3$ rules.
\begin{enumerate}
\item The total charge belongs to $q\mathbb Z$.
\item Each block has constant height modulo $m$, with equality of heights at $m=0$.
\item Crossing blocks have height difference in $\Lambda$.
\end{enumerate}
These rules define a category. In a cap the $2$ steps have the same height and opposite signs. The blocks joined by the cap therefore have the same height, and any block crossing the join crossed one of the $2$ old blocks. The other operations preserve the rules by translation and reversal of the walk. The case $\Lambda=\emptyset$ is the height family of Section~\ref{monfree}.

In fact these are all monomial families having a singleton in some row. Indeed doubling the row and capping the other legs gives $2$ singletons with opposite signs. Thus $M$ contains all differences of letters, and consists of the words of charge in $q\mathbb Z$ for some $q$. Each $H_a$ contains $M$ and must likewise be given by charge modulo $m$, the same $m$ by symmetry. A gap difference has charge equal to the difference of the $2$ heights. For different names $a,b$ the unions of double cosets $E_{ab}$ therefore amount to one symmetric set of height differences modulo $m$. The $3$ tests of \cite{list} give the stated rules.

\begin{thm}\label{permheight}
For $N\geq4$ the height categories above have reconstruction over every field of characteristic different from $2$, and also in characteristic $2$ when $0\notin\Lambda$. In positive characteristic they are cosemisimple if and only if $p>N$ and $0\in\Lambda$.
\end{thm}
\begin{proof}
Take the graph of heights modulo $m$ with adjacency given by $\Lambda$ on distinct vertices. Use $F(S_N)$ at every vertex if $0\in\Lambda$, and $F(S_N^+)$ otherwise. The shift crossed product by $\mathbb Z_q$ gives exactly the desired algebra, with $u=P^0z$ for the magic matrix at height zero. Indeed use the common sum and padding by singletons of Proposition~\ref{graphcrossed}. The local singleton, pair and $3$-block give a magic matrix, equal heights give identical matrices, and the allowed flips impose the required commutations. Conversely a shortest span block can be gathered together by commuting past the intervening legs, since every intervening block meets the outside. Its magic matrix relation then removes it. Repetition proves all the row equations.

For a quantum permutation vertex the prefix quotient of Lemma~\ref{graphprefix} has no nonzero fixed vector. To see this apply the proof of Corollary~\ref{ncprefix} to the one-unit groupoid in Theorem~\ref{arrowthm}. In the upward decomposition, remove the summands beginning with a nonempty closed interval of blocks. The remaining nonempty words have successive quotients which are copies of $Q_v$ with $v\ne\emptyset$, by filtration on the number of through blocks. None of these has a fixed vector by Theorem~\ref{extension} and its proof.

At a classical vertex the tensor powers are sums of permutation modules on the orbits of strings. For characteristic different from $2$ we have
\[
 H^1(S_N,F[S_N/S_{N-b}])=Hom(S_{N-b},F^+)=0 .
\]
Indeed restriction of a cocycle to the stabilizer and evaluation at the base coset give the indicated map. If this vanishes, choose representatives $r_x$ sending the base point to $x$ and put $a(x)=c(r_x)(x)$. Comparing $g r_y$ with $r_{gy}$ gives $c(g)(gy)=a(gy)-a(y)$. The right hand group vanishes since transpositions have order $2$. Thus the extension hypothesis of Lemma~\ref{graphprefix} holds.

Theorem~\ref{graphfixed} now gives reconstruction. Its insertions and shuffles give the indicated spans by the shortest span argument. For cosemisimplicity each vertex embeds, giving necessity. Conversely when $p>N$ and the vertices are classical, their normalized integrals give splittings into scalars and kernels of the integrals. In the graph product normal form use these kernels instead of the augmentation ideals. This is still a direct decomposition by triangularity in reduced length. Each kernel is a subcoalgebra, since both applications of the integral to its coproduct give zero. Products along nonempty reduced words therefore span subcoalgebras in the complement of the scalars. Projection onto the scalars is a normalized integral. Extend it by zero on the nonidentity shift degrees to obtain the assertion for the crossed product.
\end{proof}

Let us collect the conclusions for a general colored category. There is a restriction on the prime which is independent of every parameter in the classification.

\begin{cor}\label{allprime}
For every easy category and every $N\geq4$, cosemisimplicity in positive characteristic implies $p>N$. The category must be monomial and both stars must commute.
\end{cor}
\begin{proof}
Apply Theorem~\ref{graphnosemi} in the continuous case and Corollary~\ref{starobstruction} in the monomial case.
\end{proof}

For the converse we are left with an explicit algebra generated by ordinary permutations, described after Proposition~\ref{starrectangles}. The issue is the simultaneous presence of identifications of rows and commutations between different stars. Ordinary graph products deal with the commutations. The tree computation deals with overlapping rows when the overlaps can be added in an order with clique intersections.

\begin{question}
If both stars commute and $p>N$, is $H_D(N,F)$ always cosemisimple?
\end{question}

The reconstruction question is different even on the orthogonal list. The first case left by our results is $D_2$ in small characteristic. For instance at $N=4$ the first degree left by the $2$ switches is $16$.

\begin{question}
For $N\geq4$, does every easy category have reconstruction over every field? In particular, can the averaging on overlapping subtrees be replaced by an argument which works when $p<N$?
\end{question}

One difficulty is already visible at a single saturated vertex. There are no spare colors there for the $2$ switches. Also, prescribing the first color in the average removes a factor $N$, but the choices further along the walk still involve $N-1,N-2,\ldots$. The integral result for $B_N$ gives a separate reason to distinguish equations over the integers from their solutions over all fields.

\phantomsection
\end{document}